\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,amscd,mathtools}
\usepackage{cite,enumitem,needspace}
\usepackage{thmtools}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{question}[theorem]{Question}

\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{definition}{Definition}{Definitions}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cU}{\mathcal U}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cM}{\mathcal M}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\GW}{\mathrm{GW}}
\newcommand{\DT}{\mathrm{DT}}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\sfF}{\mathrm{sF}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\bgn}{\boldsymbol\gamma}
\newcommand{\bn}{\mathbf n}
\newcommand{\DF}{\mathsf D}
\newcommand{\GF}{\mathsf G}
\newcommand{\LL}{\mathbb L}
\newcommand{\Ltr}{\mathbb L^{\mathrm{tr}}}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fm}{\mathfrak m}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\TT}{\mathbf T}
\newcommand{\Lotimes}{\mathbin{\otimes^{\mathbf L}}}
\newcommand{\RHom}{R\mathcal H\!om}

\newcommand{\sExt}{\mathcal E\!xt}
\newcommand{\bm}{\mathrm{BM}}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator*{\colim}{colim}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\hypersetup{pdftitle={The Gromov–Witten/Donaldson–Thomas correspondence for primary insertions on smooth projective threefolds},
 pdfauthor={Qiyuan Gu},
 pdfsubject={Gromov-Witten invariants and reduced Donaldson-Thomas invariants}}
\title{The Gromov--Witten/Donaldson--Thomas correspondence\\ for primary insertions on smooth projective threefolds}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove the Gromov--Witten/Donaldson--Thomas correspondence of Maulik, Nekrasov, Okounkov and Pandharipande for primary insertions on every smooth projective complex threefold. For every nonzero curve class the reduced ideal sheaf series is the Laurent expansion of a rational function of \(q\). After normalization the substitution \(-q=e^{\ii u}\) gives the Gromov--Witten series. More generally, we prove that the same relation holds between the pushforwards of the virtual classes to the space of one-cycles, as conjectured by Maulik, Oblomkov, Okounkov and Pandharipande. We prove the corresponding statements for stable pairs and, using results of Doan, Ionel, Walpuski and Zinger, the Gopakumar--Vafa form of the stable pair invariants conjectured by Pandharipande and Thomas. The proof has two main steps. We deform the complex structure near the supports of the cycles. For every nonzero curve class, the image of each cohomology class on the cycle space in the Grothendieck group of one-cycles has a representative supported on cycles whose components all have nonnegative first Chern number. We also construct reduced Donaldson--Thomas invariants for compactly supported classes on spaces of cycles in open threefolds, by canceling the points away from the curve before virtual integration. These results reduce the correspondence to the anti-diagonal equivariant theory of local curves.
\end{abstract}

\section{Introduction}\label{sec:intro}

Gromov--Witten theory and Donaldson--Thomas theory give two ways of counting curves in a smooth projective complex threefold \(X\). The first counts stable maps from nodal curves. The second counts one-dimensional subschemes by integration over moduli spaces of ideal sheaves, whose virtual classes were constructed by Thomas~\cite{Thomas}. The two theories record multiplicities in different ways. A map can cover a smooth curve several times, whereas a subscheme can thicken it in the normal directions. Moreover, isolated points can be added to a subscheme without changing the underlying curve. Maulik, Nekrasov, Okounkov and Pandharipande conjectured that, after the contribution of zero-dimensional subschemes has been divided out, the change of variables \(-q=e^{\ii u}\) relates the generating functions of the two theories~\cite{MNOP1,MNOP2}. Here \(u\) records the Euler characteristic of the structure sheaf of the domain and \(q\) the holomorphic Euler characteristic of a subscheme.

The conjecture was motivated by the description of the Gromov--Witten theory of toric Calabi--Yau threefolds in terms of three-dimensional partitions~\cite{ORV}. It says that for a fixed curve class the Gromov--Witten invariants of all genera are encoded in a single rational function of \(q\). The Laurent coefficients of this function at \(q=0\) are integers when the insertions are integral, whereas the Gromov--Witten invariants, which are in general only rational numbers, are recovered by expanding at \(q=-1\) with the prescribed change of variables and normalization. The correspondence is one of several conjectural equivalences between curve counting theories of threefolds, for which we refer to the survey~\cite{PT13}.

The first cases were obtained by degeneration and localization. Bryan and Pandharipande computed the equivariant Gromov--Witten theory of local curves, that is, of rank-two bundles over curves~\cite{BP}, and Okounkov and Pandharipande carried out the corresponding computation for ideal sheaves~\cite{OP}. Maulik, Oblomkov, Okounkov and Pandharipande proved the correspondence for primary insertions on toric threefolds~\cite[Theorem~1]{MOOP}, by rearranging the localization formula into contributions which satisfy the correspondence separately. Pandharipande and Pixton treated Fano and Calabi--Yau complete intersections in products of projective spaces by degeneration to toric geometries~\cite{PP}, with stable pairs in place of ideal sheaves and for cohomology classes of even degree. These arguments require a torus action or a degeneration to such geometries, and neither is available for a general threefold.

For Calabi--Yau threefolds, the comparison of ideal sheaves with the stable pairs of Pandharipande and Thomas~\cite{PT} was obtained by wall-crossing in the derived category, first for topological Euler characteristics by Toda~\cite{Toda} and then for the virtual invariants by Bridgeland~\cite{Bridgeland}. A different method starts from the geometry of the curves themselves. In their proof of the Gopakumar--Vafa integrality conjecture, Ionel and Parker expressed the Gromov--Witten invariants of a symplectic Calabi--Yau manifold of real dimension six through contributions of local curves~\cite{IP}. They work with a generic almost complex structure, for which no theory of ideal sheaves is available. Pardon gave a holomorphic form of this argument. He defined the Grothendieck group of one-cycles in complex threefolds and its analogue for semi-Fano one-cycles, those whose components all have nonnegative first Chern number. He proved that local curve classes generate the latter in virtual dimension zero, that is, in cohomological degree twice the Chern number~\cite[Theorems~1.2 and~6.12]{Pardon}. The correspondence between stable maps and stable pairs for primary insertions follows when the anticanonical bundle is nef~\cite[Theorem~1.7]{Pardon}.

In this paper we prove the correspondence for primary insertions without any positivity hypothesis. We construct reduced ideal sheaf invariants on the Grothendieck group of one-cycles in virtual dimension zero, independently of the comparison with stable pairs. For \(\beta\ne0\), let \(Z(X,\beta)\) be the space of effective one-cycles of class \(\beta\) on \(X\). We show that in every degree the natural map from \(H^*(Z(X,\beta))\) to this group takes values in the image of the Grothendieck group of semi-Fano one-cycles.

\subsection{Statement of the results}\label{sec:results}

Let \(X\) be a smooth projective complex threefold and let \(0\ne\beta\in H_2(X,\Z)\). We follow the conventions of~\cite[\S\S 2.1--2.3]{MNOP2}. For \(s\ge0\) and an ordered tuple \(\bgn=(\gamma_1,\ldots,\gamma_s)\) of classes in \(H^*(X,\Q)\) we write
\[
 Z'_{\GW}(X;u\mid\bgn)_\beta
 =\sum_{\chi} u^{-2\chi}
  \int_{[\overline{\cM}'_{\chi,s}(X,\beta)]^{\vir}}
       \prod_{j=1}^s \ev_j^*\gamma_j .
\]
Here \(\overline{\cM}'_{\chi,s}(X,\beta)\) is the moduli space of stable maps of class \(\beta\) with \(s\) marked points from nodal curves \(\Sigma\) with \(\chi(\cO_\Sigma)=\chi\). The domain \(\Sigma\) may be disconnected, and the map is nonconstant on every connected component of \(\Sigma\), although it may contract irreducible components. Products are taken in the indicated order, with the graded sign convention \(\langle a,b\cap c\rangle=\langle a\smile b,c\rangle\).

Let \(I_n(X,\beta)\) be the Hilbert scheme of subschemes \(C\subset X\) of dimension at most one whose one-dimensional part has class \(\beta\) and for which \(\chi(\cO_C)=n\). Let \(\cI\) be the universal ideal on \(I_n(X,\beta)\times X\), and write \(p\) and \(\ev\) for the projections to \(I_n(X,\beta)\) and \(X\). We put
\[
 \widetilde\tau_0(\gamma)
   =p_*\bigl(-\ch_2(\cI)\smile \ev^*\gamma\bigr).
\]
The Donaldson--Thomas series and its reduction are
\begin{align}
 Z_{\DT}(X;q\mid\bgn)_\beta
   &=\sum_n q^n\int_{[I_n(X,\beta)]^{\vir}}
                    \prod_{j=1}^s\widetilde\tau_0(\gamma_j), \notag\\
 Z'_{\DT}(X;q\mid\bgn)_\beta
   &=\frac{Z_{\DT}(X;q\mid\bgn)_\beta}{Z_{\DT}(X;q)_0}.
 \label{eq:quotient}
\end{align}
The denominator in~\eqref{eq:quotient} is the degree-zero partition function without insertions, including the empty subscheme. By Li~\cite[Theorem~0.2]{Li} and Levine and Pandharipande~\cite{LP}, it equals \(M(-q)^{\int_X c_3(TX\otimes K_X)}\), where \(M(q)=\prod_{n\ge1}(1-q^n)^{-n}\), as conjectured in~\cite[Conjecture~1]{MNOP2}. Thus \Cref{thm:main} also describes the series \(Z_{\DT}(X;q\mid\bgn)_\beta\) itself.

\begin{theorem}\label{thm:main}
Let \(X\) be a smooth projective complex threefold, \(0\ne\beta\in H_2(X,\Z)\), and \(d=\int_\beta c_1(TX)\). For any \(\gamma_1,\ldots,\gamma_s\in H^*(X,\Q)\), including the empty tuple, \(Z'_{\DT}(X;q\mid\bgn)_\beta\) is the Laurent expansion at \(q=0\) of a rational function \(F_\beta(q)\in\Q(q)\). In \(\C((u))\) we have
\[
 (-\ii u)^d Z'_{\GW}(X;u\mid\bgn)_\beta
       = e^{-\ii du/2} F_\beta(-e^{\ii u}).
\]
\end{theorem}

The factor \(e^{-\ii du/2}\) is the expansion of \((-q)^{-d/2}\) for \(-q=e^{\ii u}\). Thus \Cref{thm:main} is Conjecture~3 of~\cite{MNOP2}, together with the case of primary insertions of Conjecture~2 there. Insertions of odd degree are included. For homogeneous insertions both series vanish unless \(\sum_j(|\gamma_j|-2)=2d\), where \(|\gamma_j|\) denotes the real cohomological degree.

The space \(Z(X,\beta)\) is compact. Let \(\overline{\cM}'_{\chi}(X,\beta)\) be the moduli space of stable maps as above without marked points. We write \(\cyc\) for the map sending a stable map to its image cycle with multiplicities, and for the map sending a compact subspace \(C\) of dimension at most one to its one-cycle \(\cyc(C)\), whose multiplicities are the generic lengths of \(C\).

\begin{theorem}\label{thm:cycles}
Let \(X\), \(\beta\) and \(d\) be as in \Cref{thm:main}. There is a class
\[
 \mathbf F_\beta(q)\in H_{2d}(Z(X,\beta),\Q)\otimes\Q(q)
\]
whose Laurent expansion at \(q=0\) is
\[
 \frac{1}{Z_{\DT}(X;q)_0}\sum_n q^n\,\cyc_*[I_n(X,\beta)]^{\vir} .
\]
In \(H_{2d}(Z(X,\beta),\C)\otimes\C((u))\) we have
\[
 (-\ii u)^d\sum_\chi u^{-2\chi}\,\cyc_*[\overline{\cM}'_{\chi}(X,\beta)]^{\vir}
       = e^{-\ii du/2}\,\mathbf F_\beta(-e^{\ii u}) .
\]
\end{theorem}

This is Conjecture~1 of~\cite[\S 4.2.1]{MOOP}, with the normalization of the primary correspondence. For toric threefolds it is~\cite[Corollary~1]{MOOP}. The conjecture is stated there for the Chow variety of \(X\). The natural map from \(Z(X,\beta)\) to the locus of effective one-cycles of class \(\beta\) in the Chow variety of \(X\) is a homeomorphism. \Cref{thm:main} follows from \Cref{thm:cycles} by pairing with the cohomology class on \(Z(X,\beta)\) defined by the insertions.

\begin{corollary}\label{cor:reciprocity}
With the notation of \Cref{thm:main} we have
\[
 F_\beta(q^{-1})=q^{-d}F_\beta(q).
\]
If \(X\) is a Calabi--Yau threefold and there are no insertions, then \(F_\beta\) is invariant under \(q\mapsto q^{-1}\), and
\[
 \exp\!\left(\sum_{\beta\ne0}\sum_{g\ge0}
          N_{g,\beta}\,u^{2g-2}v^\beta\right)
 =1+\sum_{\beta\ne0} F_\beta(-e^{\ii u})\,v^\beta ,
\]
where \(N_{g,\beta}\) is the Gromov--Witten invariant counting connected curves of genus \(g\) and class \(\beta\).
\end{corollary}

For Calabi--Yau threefolds \Cref{cor:reciprocity} is the statement of Conjectures~2 and~3 of~\cite{MNOP1}.

The correspondence also has a form for stable pairs. A \emph{stable pair} on \(X\) is a pure one-dimensional sheaf \(F\) together with a section \(s\) with cokernel of finite length~\cite{PT}. Let \(P_n(X,\beta)\) be the moduli space of stable pairs whose sheaf has support of class \(\beta\) and holomorphic Euler characteristic \(n\), and let \(\mathbb F\) be the universal sheaf on \(P_n(X,\beta)\times X\). We write \(\cyc(F,s)\) for the fundamental one-cycle of \(F\), with generic lengths as multiplicities. Writing \(p\) and \(\ev\) again for the projections, we put
\[
 Z_{\mathrm P}(X;q\mid\bgn)_\beta
 =\sum_n q^n\int_{[P_n(X,\beta)]^{\vir}}
     \prod_{j=1}^s p_*\bigl(\ch_2(\mathbb F)\smile\ev^*\gamma_j\bigr).
\]
The sheaf in a stable pair is pure, so no points occur away from the curve, and the series is not divided by a degree-zero series.

\begin{corollary}\label{cor:pairs}
With the notation of \Cref{thm:main,thm:cycles}, the series \(\sum_n q^n\,\cyc_*[P_n(X,\beta)]^{\vir}\) is the Laurent expansion of \(\mathbf F_\beta(q)\) at \(q=0\), and \(Z_{\mathrm P}(X;q\mid\bgn)_\beta\) is that of \(F_\beta(q)\). In particular
\[
 Z_{\mathrm P}(X;q\mid\bgn)_\beta=Z'_{\DT}(X;q\mid\bgn)_\beta ,
 \qquad
 (-\ii u)^d Z'_{\GW}(X;u\mid\bgn)_\beta
   =\left.(-q)^{-d/2}Z_{\mathrm P}(X;q\mid\bgn)_\beta\right|_{-q=e^{\ii u}} .
\]
\end{corollary}

The two displayed equalities are Conjecture~3.28 of~\cite{PT}, whose Calabi--Yau case is Conjecture~3.3 there. For Calabi--Yau threefolds with \(H^1(X,\cO_X)=0\) the first equality is Bridgeland's theorem~\cite[Theorem~1.1]{Bridgeland}.

Pandharipande and Thomas also formulated the rationality of the stable pair series in Gopakumar--Vafa form. With \(X,\beta,d\) as in \Cref{thm:main}, let \(F_{\mathrm P,\beta}\) be the series of connected stable pair invariants, defined by the logarithm of the partition function, with the insertions recorded by exponential generating variables as in~\cite[\S3.6]{PT}. When \(d=0\) and there are no insertions, the expansion in~\cite[Lemma~3.11]{PT} defines the coefficients \(n_{g,\beta}\) for \(g\in\Z\). When \(d>0\) and the insertions have even degree, the corresponding expansion is~\cite[(3.25)]{PT}. Both expansions are unique and the coefficients vanish for large \(g\). Pandharipande and Thomas conjectured that in both cases \(n_{g,\beta}=0\) for \(g<0\)~\cite[Conjectures~3.14 and~3.26]{PT}.

\begin{corollary}\label{cor:bps}
Let \(X\) be a smooth projective complex threefold. Then Conjectures~3.14 and~3.26 of~\cite{PT} hold for \(X\). For \(\beta,d\) as in \Cref{thm:main} and \(g\ge0\), the invariants \(n_{g,\beta}\) of~\cite[Lemma~3.11 and (3.25)]{PT} are the Gopakumar--Vafa invariants defined from Gromov--Witten theory by~\cite[(1.1)]{DIW} if \(d=0\), and by~\cite[(5.2)]{PT13} if \(d>0\).
\end{corollary}

The conjectures of~\cite{MNOP2} also concern descendent insertions, which involve cotangent line classes on the spaces of stable maps and higher Chern characters of the universal ideal. Descendent insertions need not come from the space of one-cycles in \(X\)~\cite[\S 4.2.1]{MOOP}. Pandharipande and Pixton formulated the descendent correspondence for stable pairs on every smooth projective threefold and proved it for toric threefolds~\cite[Theorem~7 and Conjecture~2]{PP14}. This leads to the following question.

\begin{question}
Does the descendent correspondence of~\cite[Conjecture~2]{PP14} hold for every smooth projective threefold?
\end{question}

\subsection{Classes on spaces of cycles}\label{sec:introcycles}

To compare the two theories for different complex structures we use the following spaces and groups, introduced by Pardon~\cite{Pardon}. Sheaves and cohomology have rational coefficients unless otherwise indicated.

\begin{definition}\label{def:cycles}
A \emph{family of threefolds} over a complex analytic space \(B\) is a separated holomorphic submersion \(U\to B\) of relative dimension three. Its fibers \(U_b\) need not be compact. A \emph{one-cycle} in a fiber is a finite sum \(\xi=\sum_i m_iC_i\) of distinct compact irreducible curves \(C_i\) with integral multiplicities \(m_i>0\), and \(|\xi|=\bigcup_iC_i\) is its support. The empty sum is allowed. We write \(Z_d(U/B)\) for the space of one-cycles in the fibers of \(U\to B\) on which the first Chern class of the fiber has degree \(d\), and \(\pi\) for its projection to \(B\). A one-cycle \(\xi\) in \(U_b\) is \emph{semi-Fano} if
\[
 \int_{C_i}c_1(TU_b)\ge0\qquad\text{for every }i ,
\]
and \(Z_d^{\sfF}(U/B)\subset Z_d(U/B)\) is the subspace of semi-Fano cycles. We use the topology of the relative Barlet space~\cite{Barlet},~\cite[\S 2.1]{Pardon}. On nonempty cycles the support varies continuously in the Hausdorff topology. In a chart adapted to a cycle, projection onto a disk makes nearby cycles branched coverings of the same degree, counted with multiplicity. The symmetric functions of their fibers converge locally uniformly on the disk.
\end{definition}

The first Chern number is locally constant, so \(Z_d(U/B)\) is open and closed in the space of all one-cycles. If \(\xi_\nu\to\xi\) and \(C_\nu\) is a component of \(\xi_\nu\), then a subsequence of the \(C_\nu\) converges to a nonzero effective sum of components of \(\xi\). Hence \(Z_d^{\sfF}(U/B)\) is open in \(Z_d(U/B)\).

For a finite simplicial complex \(B\), a family over \(B\) is defined on a neighborhood of its geometric realization \(\lvert B\rvert\) in its complexification~\cite[Definition~2.7]{Pardon}. We restrict the spaces of cycles to \(\lvert B\rvert\) and write \(B\) for this realization. In particular we can pull an analytic family back by a map that is real analytic on each simplex~\cite[Corollary~2.6]{Pardon}.

\begin{definition}\label{def:groups}
The indexing category has as objects the families \(U/B\) over finite simplicial complexes. A morphism from \(U'/B'\) to \(U/B\) consists of an injective simplicial map \(\sigma:B'\hookrightarrow B\) and an open embedding \(U'\hookrightarrow U\times_B B'\) over \(B'\). With \(\omega_B\) the rational dualizing complex of \(B\), the \emph{Grothendieck groups of one-cycles} are
\begin{equation}\label{eq:groups}
 G_d^r=\colim_{U/B} H_c^r(Z_d(U/B),\pi^*\omega_B),
 \qquad
 G_d^{r,\sfF}=\colim_{U/B} H_c^r(Z_d^{\sfF}(U/B),\pi^*\omega_B)
\end{equation}
as in~\cite[Definitions~2.2, 3.1 and~3.13]{Pardon}. The transition map first extends by zero along the open embedding on cycle spaces and then applies the pullback by \(\pi\) of the trace \(R\sigma_!\omega_{B'}\to\omega_B\), using proper base change for \(\sigma\). Two morphisms induce the same map if they extend to a single morphism from the product family over \(B'\times[0,1]\), triangulated using a local ordering of \(B'\). The quotient category obtained by these identifications is filtered~\cite[Lemma~3.2]{Pardon}. The virtual dimension of a class of degree \(r\) and Chern number \(d\) is \(2d-r\). Extension by zero from the semi-Fano locus induces \(\iota:G_d^{r,\sfF}\to G_d^r\).
\end{definition}

For an oriented real manifold \(B\) of dimension \(s_B\) without boundary, \(\omega_B=\Q_B[s_B]\), so the groups in the colimit are ordinary compactly supported cohomology in degree \(r+s_B\). A class of degree \(r\) with compact support on the space of cycles of a single threefold defines an element of \(G_d^r\). For \(\alpha\in H^r(Z(X,\beta))\) we write \(\mathbf 1_\beta\alpha\in G_d^r\) for the element given by extending \(\alpha\) by zero to the space of all one-cycles on \(X\). Integration over the cycles takes a class \(\gamma\in H^j(X)\) to a class \(\kappa(\gamma)\in H^{j-2}(Z(X,\beta))\), defined in~\eqref{eq:kappa}. On the Hilbert scheme, \(\widetilde\tau_0(\gamma)=\cyc^*\kappa(\gamma)\). On the stable map side, forgetting the marked point pushes the virtual class with insertion \(\ev_1^*\gamma\) forward to the unmarked virtual class capped with \(\cyc^*\kappa(\gamma)\) (\Cref{lem:insertions}). For homogeneous \(\gamma_1,\ldots,\gamma_s\) the insertions are therefore encoded by the element
\begin{equation}\label{eq:primaryclass}
 \alpha(X,\beta,\bgn)=\mathbf 1_{\beta}\prod_{j=1}^s\kappa(\gamma_j)
 \in G_d^r,\qquad r=\sum_j(|\gamma_j|-2).
\end{equation}

Pardon's positivity hypothesis concerns every component of a cycle separately. Put \(k_i=\int_{C_i}c_1(TX)\). The dimension estimate in~\cite[Lemma~6.3]{Pardon} uses \(\sum_i k_i\le\sum_i m_i k_i\). A component with \(m_i>1\) and \(k_i<0\) can reverse this inequality even when \(d\ge0\). Our first main result removes such components for all classes coming from a smooth projective threefold.

\begin{theorem}\label{thm:move}
Let \(X\) be a smooth projective complex threefold, let \(0\ne\beta\in H_2(X,\Z)\), and put \(d=\int_\beta c_1(TX)\). For every integer \(r\) and every class \(\alpha\in H^r(Z(X,\beta),\Q)\), the element \(\mathbf 1_\beta\alpha\) lies in the image of \(\iota:G_d^{r,\sfF}\to G_d^r\).
\end{theorem}

When the anticanonical bundle is nef, all one-cycles on \(X\) are semi-Fano and Pardon's generation theorem applies directly in degree \(2d\)~\cite[Theorems~1.2 and~6.12]{Pardon}. By \Cref{thm:move} the same reduction holds for arbitrary smooth projective threefolds. For \(\alpha\in H^{2d}(Z(X,\beta),\Q)\), the element \(\mathbf 1_\beta\alpha\) is a rational linear combination of products of the images of the local curve classes of \Cref{prop:generators}. In particular, two multiplicative maps on \(\bigoplus_dG_d^{2d}\) that agree on these classes agree on the elements~\eqref{eq:primaryclass} of degree \(2d\) for every smooth projective threefold.

The virtual classes of stable maps define a linear map \(\GF:\bigoplus_dG_d^{2d}\to\Q((u))\), whose value on \(\mathbf 1_\beta\alpha\), for \(\alpha\in H^{2d}(Z(X,\beta))\), is the pairing of \(\alpha\) with \(\sum_\chi u^{-2\chi}\cyc_*[\overline{\cM}'_{\chi}(X,\beta)]^{\vir}\)~\cite[\S 3.5]{Pardon}. Our second main result is the analogue for reduced ideal sheaf invariants.

\begin{theorem}\label{thm:reduced}
There is a linear map
\[
 \DF:\bigoplus_d G_d^{2d}\longrightarrow\Q((q))
\]
whose value on a compactly supported class in a smooth projective family over a connected base is the ideal sheaf series with that class pulled back from the space of cycles, divided by the degree-zero series of a fiber. In particular
\(\DF(\alpha(X,\beta,\bgn))=Z'_{\DT}(X;q\mid\bgn)_\beta\) for \(r=2d\).
\end{theorem}

For a projective family, the integration in \Cref{thm:reduced} pairs the relative virtual class with a class with coefficients in \(\pi^*\omega_B\).

\subsection{Outline of the proof}\label{sec:outline}

Let \(\alpha\in H^{2d}(Z(X,\beta),\Q)\), and let \(\widehat\alpha\in G_d^{2d,\sfF}\) be a class with \(\iota(\widehat\alpha)=\mathbf 1_\beta\alpha\), which exists by \Cref{thm:move}. The pairings of \(\alpha\) with the two series in \Cref{thm:cycles} are \(\GF(\iota(\widehat\alpha))\) and \(\DF(\iota(\widehat\alpha))\). By Pardon's theorem \(\widehat\alpha\) is a linear combination of products of local curve classes. The freedom to choose representatives in this theorem lets us specialize the two fiber weights to \(1\) and \(-1\). We can then compare the absolute local curve formulas of Bryan and Pandharipande~\cite{BP} and Monavari~\cite{Mon} directly, as we do in \Cref{sec:local}.

The main step is \Cref{thm:move}, proved in \Cref{sec:moving}. For a generic almost complex structure on \(X\) there are no simple closed holomorphic curves with negative first Chern number, because their expected dimension is negative. The families in~\eqref{eq:groups}, however, must be holomorphic, as ideal sheaves have no meaning otherwise, and the complex structure of \(X\) may admit no deformations at all. We use that a cycle only depends on the complex structure near its support. In suitable coordinates \((z,w)\in\C\times\C^2\) we perturb the complex structure by a function \(A(z,w)\) in such a way that \(z\) remains holomorphic. Such perturbations suffice for transversality wherever \(z\) is regular on a curve, and the perturbed structure is integrable wherever \(A\) does not depend on \(w\). We subdivide the \(w\)-space into small cubes and evaluate \(A(z,w)\) at a fixed \(w\) in each cube. Given a support of finite two-dimensional measure, we can translate the grid so that the part of the support on its walls projects to a null set in the \(z\)-plane. Cutting off near this set makes the approximation smooth and locally independent of \(w\) near the support. The approximation to the generic perturbation holds along the support outside the inverse image of a small neighborhood of the projected set. These structures depend on the support of the cycle. We combine finitely many of them into one analytic family over a simplex, and a Thom class selects the graph \(\Gamma_\epsilon\) of the parameters adapted to each support. Since the perturbation changes the complex structure only through \(\dd z\), it has little effect on tangent planes which are nearly vertical for the projection \(z\), and the error of the approximation is controlled by the area of the projection of a cycle to the \(z\)-plane. An estimate for this projected area, which does not involve derivatives of the perturbation, shows that every cycle on \(\Gamma_\epsilon\) over \(t=1\) is semi-Fano. To carry a class \(\alpha\) along the deformation, we regard cycles as integral currents. For small perturbations the cycles are close to \(Z(X,\beta)\) in the space of currents, and by continuity of cohomology \(\alpha\) extends to a neighborhood of \(Z(X,\beta)\) in this space.

The second new step is a cancellation, carried out in \Cref{sec:labels}. For an open threefold the map from the space of subschemes to the space of cycles is not proper, since an isolated point can leave every compact subset. Neither the numerator nor the denominator of~\eqref{eq:quotient} is then defined, and we have to construct their quotient directly. We expand the reciprocal of the denominator as an alternating sum over ordered lists of point schemes, so that a coefficient of the quotient involves one subscheme carrying the curve and a list of point schemes, distinguished by labels. Near a point away from the curve the labels can be interchanged, independently of the labels at other points, and the alternating sum over all labelings of a configuration vanishes as soon as one of its points lies off the curve. For two distinct points of length one, for instance, there is one labeling without additional labels, three use one additional label and two use two, and \(1-3+2=0\). We prove this for sheaves on a space of configurations, before any virtual class enters. What remains is supported on the configurations whose points all lie on the curve, where properness holds, and virtual integration gives \Cref{thm:reduced} in \Cref{sec:reduced}.

\Cref{sec:prelim} proves the two correspondence theorems and \Cref{cor:reciprocity} using \Cref{thm:move,thm:reduced} and the comparison on the semi-Fano locus. \Cref{app:pairs} gives the construction for stable pairs and the proofs of \Cref{cor:pairs,cor:bps}. \Cref{sec:ideals} proves the compactness statements for subschemes of open threefolds, and \Cref{sec:virtual} constructs the obstruction theory for ideal sheaves in analytic families and shows its compatibility with relabeling. \Cref{app:maps} gives the construction for stable maps.

\section{Proof of the correspondence}\label{sec:prelim}

\subsection{One-cycles and primary insertions}\label{sec:primary}

Let \(X\) be a smooth manifold, and let \((\xi_v)_{v\in V}\) be a continuous family of compact one-cycles with supports in \(X\), where the complex structures near the supports are given locally by holomorphic charts varying continuously with \(v\). Let \(\pi_\Xi:\Xi\to V\) be the incidence space of pairs \((v,x)\) with \(x\in|\xi_v|\), which we assume to be proper over \(V\), and let \(\ev:\Xi\to X\) be the evaluation map. For \(\gamma\in H^j(X)\) we put
\begin{equation}\label{eq:kappa}
 \kappa(\gamma)=\tr_\xi(\ev^*\gamma)\in H^{j-2}(V),\qquad
 \tr_\xi:R(\pi_\Xi)_*\Q_\Xi\longrightarrow R^2(\pi_\Xi)_*\Q_\Xi[-2]
                 \longrightarrow \Q_V[-2].
\end{equation}
The first arrow is truncation, since the fibers of \(\pi_\Xi\) have real dimension at most two. The second evaluates a class on the fundamental cycle \([\xi_v]\), the sum of the fundamental classes of the components with their multiplicities.

\begin{lemma}\label{lem:trace}
Evaluation on the cycles \([\xi_v]\) defines a morphism of sheaves \(R^2(\pi_\Xi)_*\Q_\Xi\to\Q_V\), and \(\kappa(\gamma)\) commutes with base change in \(V\). The class of \(\xi_v\) in \(H_2(X,\Z)\) is locally constant in \(v\).
\end{lemma}

\begin{proof}
We fix \(v\) and take an arbitrarily small regular neighborhood of \(|\xi_v|\) in \(X\) which retracts onto \(|\xi_v|\). Such neighborhoods are obtained by triangulating the curve in the ambient manifold. The second integral homology of \(|\xi_v|\) is free on its irreducible components, because the normalization identifies only finitely many points. The coefficients of a nearby cycle in this basis are its intersection numbers with small disks transverse to the components at general smooth points, and these are the local covering degrees in \Cref{def:cycles}. They do not change when the disks are moved in the charts, as the boundaries of the disks stay away from the supports. Thus the class of \(\xi_{v'}\) in the homology of the neighborhood, and hence in \(H_2(X,\Z)\), is constant for \(v'\) near \(v\). By proper base change, a germ of \(R^2(\pi_\Xi)_*\Q_\Xi\) at \(v\) is represented by a class on such a neighborhood, so its evaluation is locally constant as well. The construction is compatible with base change.
\end{proof}

For a smooth projective threefold \(X\) we take \(V=Z(X,\beta)\). Fix \(\chi\) and write \(M_s=\overline{\cM}'_{\chi,s}(X,\beta)\). For \(s\ge1\), let \(p_s:M_s\to M_{s-1}\) forget the last marking and stabilize the map.

\begin{lemma}\label{lem:insertions}
For \(\gamma\in H^*(X)\) and \(s\ge1\),
\[
 p_{s*}\bigl(\ev_s^*\gamma\cap[M_s]^{\vir}\bigr)
     =\cyc^*\kappa(\gamma)\cap[M_{s-1}]^{\vir}.
\]
On \(I_n(X,\beta)\) we have \(\cyc^*\kappa(\gamma)=\widetilde\tau_0(\gamma)\).
\end{lemma}

\begin{proof}
Since the map is nonconstant on every connected component, \(p_s\) is the universal curve over \(M_{s-1}\), and the cycle map of \(M_s\) factors through \(p_s\). The virtual class of \(M_s\) is the flat pullback of that of \(M_{s-1}\) by~\cite[Theorem~6, Axiom~IV]{Behrend}. For a disconnected domain we order the components, sum over the component carrying the new marking, and pass to the quotient by the finite group of permutations.

On each fiber of \(p_s\) the evaluation map pushes the fundamental class forward to the image cycle with its multiplicities. Contracted components contribute zero. The first equality follows from~\eqref{eq:kappa} and the projection formula. The remaining evaluation classes pull back from \(M_{s-1}\).

For the second assertion we put \(V=I_n(X,\beta)\). Let \(\pi_{\widetilde\Xi}:\widetilde\Xi\to V\) be the support of the universal quotient \(\cO/\cI\) in \(V\times X\), including the isolated points, and let \(p:V\times X\to V\) be the projection. By the complex orientation of \(X\) we have \(p^!\Q_V=\Q_{V\times X}[6]\), and adjunction and truncation give
\begin{equation}\label{eq:trace-support}
 H^4_{\widetilde\Xi}(V\times X,\Q)
 \simeq\Hom(R(\pi_{\widetilde\Xi})_!\Q_{\widetilde\Xi},\Q_V[-2])
 \simeq\Hom(R^2(\pi_{\widetilde\Xi})_*\Q_{\widetilde\Xi},\Q_V).
\end{equation}
By~\eqref{eq:trace-support} it suffices to compare the two maps on stalks.

A locally free resolution of \(\cO/\cI\) is exact off \(\widetilde\Xi\) and defines a second Chern character with support in \(\widetilde\Xi\). On a fiber its value on a component of the curve is the generic length of the subscheme along this component. To see this, we intersect with a transverse complex surface at a general smooth point of the component. The resulting module of finite length has a composition series whose quotients are residue fields, and each of them contributes one by the Koszul resolution in two variables. Isolated points have no second cohomology. Hence the supported character corresponds to \(\tr_\xi\) under~\eqref{eq:trace-support}. Forgetting the supports, we obtain \(\ch_2(\cO/\cI)=-\ch_2(\cI)\), and the assertion follows.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main} assuming \Cref{thm:cycles}]
By multilinearity we may take the insertions to be homogeneous. Both series vanish unless \(\sum_j(|\gamma_j|-2)=2d\). In this degree we pair the identity in \Cref{thm:cycles} with \(\prod_j\kappa(\gamma_j)\) in the indicated order. On the Gromov--Witten side we apply \Cref{lem:insertions} successively, forgetting the markings in reverse order. At each step the projection formula leaves the factors in their original order, also for odd classes~\cite[(3.27)--(3.31)]{Pardon}. On the Donaldson--Thomas side we use \(\cyc^*\kappa(\gamma_j)=\widetilde\tau_0(\gamma_j)\). Thus we may take
\[
 F_\beta(q)=\left\langle\prod_j\kappa(\gamma_j),\mathbf F_\beta(q)\right\rangle .
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of \Cref{cor:reciprocity}]
The powers of \(u\) in \(Z'_{\GW}\) are even. Replacing \(u\) by \(-u\) in \Cref{thm:main} therefore multiplies the left hand side by \((-1)^d\), and we obtain \(F_\beta(-e^{-\ii u})=(-1)^de^{-\ii du}F_\beta(-e^{\ii u})\). For \(q=-e^{\ii u}\) the factor is \(q^{-d}\). Since \(q+1=-\ii u+O(u^2)\) is a local parameter at \(q=-1\), the identity of Laurent expansions is an identity of rational functions.

When \(d=0\) and there are no insertions, summing over unordered collections of connected components gives the exponential, where the automorphisms permuting the components account for the factorials. The degree in a projective embedding bounds the number of nonconstant components, and by compactness of the Chow varieties only finitely many homology classes occur in a given degree. Hence the identity holds coefficient by coefficient in \(v\).
\end{proof}

\subsection{Reduction to the semi-Fano locus}\label{sec:reduction}

\begin{proposition}\label{prop:product}
Exterior product makes \(\bigoplus_{d,r}G_d^r\) and \(\bigoplus_{d,r}G_d^{r,\sfF}\) bigraded algebras with both \(d\) and \(r\) additive. The map \(\iota\) preserves products, and \(\GF\) is multiplicative on \(\bigoplus_d G_d^{2d}\).
\end{proposition}

\begin{proof}
For two families \(U/B\) and \(U'/B'\) the space of cycles of
\[
 (U\times B')\sqcup(B\times U')\longrightarrow B\times B'
\]
is the product of their spaces of cycles. The same holds on the semi-Fano loci. The exterior product passes to the colimits by~\cite[Definition~3.8 and \S 3.3]{Pardon} and commutes with extension by zero. A stable map to this disjoint union splits uniquely into a pair of stable maps, allowing the empty map on either side. The obstruction theories in \Cref{app:maps} split accordingly, so the virtual classes are exterior products. Since the Euler characteristics add, the stable map series multiply.
\end{proof}

By \Cref{thm:move}, proved in \Cref{sec:moving}, every class \(\mathbf 1_\beta\alpha\) occurring in \Cref{thm:cycles} belongs to the image of \(\iota\). We use the map \(\DF\) of \Cref{thm:reduced}, constructed in \Cref{sec:reduced}, to compare the two theories on this image. The following proposition is proved in \Cref{sec:local}.

\begin{proposition}\label{prop:semifano}
Let \(a\in\operatorname{im}(\iota:G_d^{2d,\sfF}\to G_d^{2d})\). There is a rational function \(R_a(q)\in\Q(q)\) whose Laurent expansion at \(q=0\) is \(\DF(a)\) and which satisfies
\[
 (-\ii u)^d\,\GF(a)=e^{-\ii du/2}R_a(-e^{\ii u}).
\]
\end{proposition}

\begin{proof}[Proof of \Cref{thm:cycles}]
For \(\alpha\in H^{2d}(Z(X,\beta),\Q)\), put \(a=\mathbf 1_\beta\alpha\). By the definition of \(\GF\) and \Cref{thm:reduced}, the pairings of the Gromov--Witten and reduced Donaldson--Thomas series with \(\alpha\) are \(\GF(a)\) and \(\DF(a)\), respectively. By \Cref{thm:move} we can apply \Cref{prop:semifano} to \(a\). The rational function \(R_a(q)\) is uniquely determined by its Laurent expansion at zero, so \(\alpha\mapsto R_{\mathbf 1_\beta\alpha}\) is linear. The compact analytic space \(Z(X,\beta)\) has finite-dimensional rational cohomology. Thus the map is represented by a class
\[
 \mathbf F_\beta(q)\in H_{2d}(Z(X,\beta),\Q)\otimes_\Q\Q(q).
\]
Pairing with arbitrary \(\alpha\) gives both assertions by \Cref{prop:semifano}.
\end{proof}

\section{Deformation to semi-Fano cycles}\label{sec:moving}

In this section we prove \Cref{thm:move}. We fix a projective embedding \(X\subset\PP^R\), the corresponding integral Kähler form \(\omega\) with its metric \(g_0\), and the complex structure \(J_0\) of \(X\). If \(\beta\) is not the class of an effective cycle, then \(Z(X,\beta)\) is empty. Assume that \(\beta\) is effective and nonzero, and put \(\omega(\beta)=\int_\beta\omega>0\). Throughout this section \(C_0\) denotes a positive constant which may depend on these data, the charts in \Cref{lem:charts} and the fixed cutoffs in \Cref{sec:approximation}. Its value may change from line to line.

\subsection{Perturbations preserving local projections}\label{sec:perturb}

\begin{lemma}\label{lem:charts}
There are finitely many pairwise disjoint open subsets \(X_i\subset X\), each relatively compact in a coordinate neighborhood with coordinates \((z_i,w_i)\in\C\times\C^2\), such that every compact irreducible complex curve in \(X\) has a smooth point in some \(X_i\) where \(\dd z_i\) is nonzero on its tangent line.
\end{lemma}

\begin{proof}
By the maximum principle no compact curve is contained in a coordinate ball. A Lebesgue number of a finite cover by coordinate balls is therefore a positive lower bound \(\delta_0\) for the diameter of every compact curve. We put \(N_R=\binom{R+1}{2}\) and cover \(X\) by finitely many strictly pseudoconvex coordinate balls of diameter less than \(\delta_0/(N_R+1)\). Deleting from each ball the closures of the preceding ones we obtain the sets \(X_i\). No boundary sphere contains an open piece of a complex curve, so a curve meets the union of the \(X_i\) in a dense open subset. It follows that every curve meets at least \(N_R\) of the \(X_i\). Indeed, the distances from an endpoint of a diameter of the curve fill an interval of length at least \(\delta_0\), and this interval is covered by the images of the closures of the sets \(X_i\) which the curve meets.

If the balls are small enough, we can take \(z_i=F_i/G_i\) as a coordinate on a larger neighborhood of the closure of \(X_i\), where \(F_i\) and \(G_i\) are linear forms on \(\C^{R+1}\) and \(G_i\) has no zeros there. This property persists under small changes of the forms. Since decomposable forms span \(\bigwedge^2(\C^{R+1})^*\), which has dimension \(N_R\), we can choose the forms so that any \(N_R\) of the two-forms \(F_i\wedge G_i\) are linearly independent. Suppose that the assertion fails for some curve. Then \(z_i\) is constant on an open piece of the curve for each \(X_i\) which it meets, and hence \(F_i/G_i\) is constant on the curve as a meromorphic function. Let \(x\) and \(y\) represent two distinct points of the curve in \(\C^{R+1}\). Then \(x\wedge y\ne0\) is annihilated by \(N_R\) linearly independent two-forms, a contradiction.
\end{proof}

We fix the sets \(X_i\) and the coordinates of \Cref{lem:charts}.

\begin{definition}\label{def:perturb}
A \emph{perturbation} \(A\) is a collection of smooth functions \(A_i=(A_i^1,A_i^2):X_i\to\C^2\) with compact support. The almost complex structure \(J_A\) on \(X\) equals \(J_0\) outside the sets \(X_i\), and in \(X_i\), with \((z,w)=(z_i,w_i)\), it is given by
\begin{equation}\label{eq:perturb}
 T^{0,1}_{J_A}=
 \left\langle\partial_{\bar z}+
      \sum_{\nu=1}^2 A_i^\nu(z,w)\,\partial_{w_\nu},\
      \partial_{\bar w_1},\partial_{\bar w_2}\right\rangle .
\end{equation}
We write \(\|A\|_\infty=\max_i\|A_i\|_\infty\). For an almost complex structure \(J\), a \emph{\(J\)-holomorphic cycle} is a finite sum, with positive integral multiplicities, of images of simple \(J\)-holomorphic maps from closed connected Riemann surfaces.
\end{definition}

The function \(z_i\) is \(J_A\)-holomorphic on \(X_i\). Near a point where \(A_i\) is independent of \(w\), the structure \(J_A\) is integrable, with holomorphic coordinates \(z\) and \(w-\Phi(z,\bar z)\) for a local solution of \(\partial_{\bar z}\Phi=A_i\). We consider only perturbations with \(\|A\|_\infty\le\epsilon_0\). Here \(\epsilon_0>0\) is fixed so small that all the structures \(J_A\) are tamed by \(\omega\) and that the \(g_0\)-area of every \(J_A\)-complex line is at most \(C_0\) times its \(\omega\)-area. The first Chern class of \(J_A\) is that of \(J_0\).

\begin{lemma}\label{lem:currents}
Let \(J\) be a smooth almost complex structure on \(X\) with a \(J\)-Hermitian metric \(g_J\), and put \(\sigma_J=g_J(J\,\cdot,\cdot)\). Let \(T_\nu\) be closed integral two-currents on \(X\) of bounded mass such that
\begin{equation}\label{eq:defect}
 \mathbf M_{g_J}(T_\nu)-T_\nu(\sigma_J)\longrightarrow0 .
\end{equation}
Then a subsequence converges weakly to a \(J\)-holomorphic cycle, which may be zero. In particular, \eqref{eq:defect} holds if \(T_\nu\) are \(J_\nu\)-holomorphic cycles and \(J_\nu\to J\) uniformly.
\end{lemma}

\begin{proof}
If \(J_\nu\to J\) uniformly, then \(1-\sigma_J(v)\to0\) uniformly on the \(g_J\)-unit simple bivectors \(v\) spanning positively oriented \(J_\nu\)-complex lines. The mass bound gives~\eqref{eq:defect}.

In general, by~\cite[Theorem~4.10]{DW} a subsequence converges weakly to a closed integral current \(T\). Lower semicontinuity and the comass bound give \(\mathbf M_{g_J}(T)\le T(\sigma_J)\le\mathbf M_{g_J}(T)\). Thus \(T\) is semicalibrated by \(\sigma_J\), and~\cite[Lemma~5.5]{DW} applies.
\end{proof}

For a \(J_A\)-holomorphic cycle \(T\), the density bound of Kleiner and Lang~\cite[Definition~3.1 and Lemma~3.3]{KL} gives
\begin{equation}\label{eq:lowerarea}
 \int_{T\cap B_{g_0}(x,\varrho)}\omega\ \ge\ \varrho^2/C_0
 \qquad (x\in|T|,\ 0<\varrho<\varrho_0)
\end{equation}
with \(C_0,\varrho_0\) independent of \(A,T,x\). Indeed, restrict \(T\) to a closed Euclidean coordinate ball with regular radius between two fixed radii. On almost every interior subball, the restriction and any competitor with the same boundary in the coordinate ball have the same integral of \(\omega\) by exactness. Uniform tameness and the comass bound for \(\omega\) thus give a uniform quasi-minimizing constant relative to the boundary sphere. The coning inequality holds in the convex coordinate ball. A finite cover by smaller concentric balls gives the metric comparisons and a common \(\varrho_0\).

\begin{lemma}\label{lem:extend}
Let \(\mathbf I\) be the set of closed integral two-currents on \(X\) of mass at most \(M_0\), with the weak topology, where \(M_0\) is a bound for the \(g_0\)-masses of the \(J_A\)-holomorphic cycles of class \(\beta\) for all perturbations \(A\). Sending a cycle to its current of integration embeds \(Z(X,\beta)\) as a closed subspace of \(\mathbf I\). For every \(\alpha\in H^r(Z(X,\beta))\) there are an open neighborhood \(\mathcal V\) of \(Z(X,\beta)\) in \(\mathbf I\), a class \(\widetilde\alpha\in H^r(\mathcal V)\) restricting to \(\alpha\), and \(0<\epsilon_1\le\epsilon_0\), such that \(\mathcal V\) contains every \(J_A\)-holomorphic cycle of class \(\beta\) with \(\|A\|_\infty\le\epsilon_1\).
\end{lemma}

\begin{proof}
The space \(\mathbf I\) is compact by~\cite[Theorem~4.10]{DW}, and it is metrizable, since on currents of bounded mass the weak topology is defined by countably many forms. Suppose that cycles \(\xi_\nu\) converge to \(\xi\) in \(Z(X,\beta)\). By \Cref{lem:currents} every subsequence of their currents has a further subsequence which converges to a \(J_0\)-holomorphic cycle, and the support of the limit is contained in \(|\xi|\). Its multiplicities are the degrees of the branched coverings in \Cref{def:cycles}, which agree with those of \(\xi\). Hence the currents of the \(\xi_\nu\) converge to that of \(\xi\). The map from \(Z(X,\beta)\) to \(\mathbf I\) is therefore continuous. It is injective, and \(Z(X,\beta)\) is compact, so it is a closed embedding. The cohomology of a closed subspace of a compact metrizable space is the colimit of the cohomology of its open neighborhoods. This gives \(\mathcal V\) and \(\widetilde\alpha\).

Suppose that no \(\epsilon_1\) exists for \(\mathcal V\). Then there are perturbations \(A_\nu\) with \(\|A_\nu\|_\infty\to0\) and \(J_{A_\nu}\)-holomorphic cycles \(T_\nu\) of class \(\beta\) which are not in \(\mathcal V\). By \Cref{lem:currents} a subsequence converges weakly to a \(J_0\)-holomorphic cycle \(T\). By~\eqref{eq:lowerarea} no sequence of points in the supports of the \(T_\nu\) has a limit point outside the support of \(T\). Thus the \(T_\nu\) are eventually contained in a regular neighborhood of the support of \(T\) as in the proof of \Cref{lem:trace}. The second integral homology of this neighborhood is free, so the class of \(T_\nu\) in it is determined by the values of \(T_\nu\) on closed two-forms, and these converge to the values of \(T\). Hence \(T_\nu\) and \(T\) are homologous for large \(\nu\), and \(T\) is an element of \(Z(X,\beta)\). Since \(\mathcal V\) is open, it contains \(T_\nu\) for large \(\nu\), a contradiction.
\end{proof}

\begin{lemma}\label{lem:generic}
There is a perturbation \(A\), with \(\|A\|_\infty\) as small as desired, for which every simple closed \(J_A\)-holomorphic curve of \(\omega\)-area at most \(\omega(\beta)\) has nonnegative first Chern number.
\end{lemma}

\begin{proof}
We first choose nonnegative functions \(\rho_i\in C^\infty_c(X_i)\) such that every nonempty \(J_0\)-holomorphic cycle \(T\) of area at most \(\omega(\beta)\) satisfies
\begin{equation}\label{eq:positive}
 \sum_i T(\rho_i z_i^*\dd a)>0 ,
\end{equation}
where \(\dd a\) is the Euclidean area form on \(\C\). By \Cref{lem:charts} such functions exist for each cycle. Since \(\omega\) is integral, the area of a nonempty cycle is at least \(1\), so these cycles form a compact set of currents by \Cref{lem:currents}, and a finite sum of the functions suffices for all of them. The inequality~\eqref{eq:positive} also holds for all nonempty \(J_A\)-holomorphic cycles of area at most \(\omega(\beta)\) if \(\|A\|_\infty\) is sufficiently small. Otherwise there would be a sequence of such cycles with \(\|A\|_\infty\to0\) violating it. By \Cref{lem:currents} a subsequence would converge to a \(J_0\)-holomorphic cycle of area at least \(1\) violating~\eqref{eq:positive}.

Fix open sets \(V_i\) with \(\supp\rho_i\subset V_i\Subset X_i\). Among smooth variations compactly supported in the \(V_i\), choose a sequence \((v_j)\) whose span is dense in the uniform norm. Rescale them so that \(\|v_j\|_{C^j}\le2^{-j}\). For \(\mathbf c=(c_j)\in\ell^1\) the sum \(L(\mathbf c)=\sum_j c_jv_j\) defines a continuous linear map to each \(C^k\). We take \(A=L(\mathbf c)\) for \(\mathbf c\) in a small open ball about zero. At every parameter the image of the differential contains the span of the \(v_j\).

We consider the universal Cauchy--Riemann operator over this parameter ball, as in~\cite[\S\S 3--4, in particular Lemma~4.39 and Proposition~4.55]{Wendl}. It acts on pairs consisting of a point of a Teichmüller slice for the domain \(\Sigma\) and a \(W^{2,p}\) map \(f\), \(p>2\), and takes values in \(W^{1,p}\) sections. The injective points of a simple curve \(f\) form a dense open set. For a solution of area at most \(\omega(\beta)\), \eqref{eq:positive} gives an open set of injective points mapping into some \(V_i\) on which \(\dd(z_i\circ f)\ne0\). In a domain coordinate \(\zeta\) the equations there are
\[
 z_{\bar\zeta}=0,\qquad w_{\bar\zeta}=A_i(z,w)\,\overline{z_\zeta}.
\]
At each of these points the parameter derivatives span the \(w\)-directions by density in the finite-dimensional fiber. These directions are complementary to the tangent line of the curve. Variations of the equation in the tangent direction are supplied by variations of the complex structure of the domain. Each of these splits into a direction of the Teichmüller slice and a Lie derivative, and by simultaneous reparametrization of the map and the domain the contribution of the Lie derivative lies in the image of the linearization in the direction of the map.

By elliptic regularity for the formal adjoint, every functional annihilating the image of the linearized operator is represented by a smooth section. On the chosen set of injective points one can localize smooth variations in the target. Density in the uniform norm suffices to pair all such variations with this section, so the section vanishes on that open set. By unique continuation it vanishes everywhere. The linearization for fixed parameters is Fredholm, so the full linearization is surjective with a bounded right inverse.

We restrict to the open set of simple solutions which have an open set of injective points as above. It contains every simple solution of area at most \(\omega(\beta)\). The projection from this universal solution space to the parameter ball is Fredholm of real index
\[
 6-6g+2\langle c_1(TX),f_*[\Sigma]\rangle+\dim_{\R}\cT_g
 =2\langle c_1(TX),f_*[\Sigma]\rangle+\dim_{\R}\Aut^0(\Sigma),
\]
where \(g\) is the genus of \(\Sigma\), \(\cT_g\) the Teichmüller slice and \(\Aut^0(\Sigma)\) the identity component of the automorphism group. The kernel of the differential of the projection contains the infinitesimal automorphisms of \(\Sigma\), which act injectively on the simple map \(f\). At a regular value the first Chern number is therefore nonnegative. The assertion follows from the Sard--Smale theorem applied to countably many slices in all genera.
\end{proof}

We fix a class \(\alpha\in H^r(Z(X,\beta))\), and \(\mathcal V\), \(\widetilde\alpha\) and \(\epsilon_1\) as in \Cref{lem:extend}. We also fix a perturbation \(A\) as in \Cref{lem:generic} with \(\|A\|_\infty\le\epsilon_1\), and write \(J_*=J_A\). Let \(g_*=(g_0+J_*^*g_0)/2\) be the associated \(J_*\)-Hermitian metric, and put \(\sigma_*=g_*(J_*\,\cdot,\cdot)\). In each \(X_i\) we choose a relatively compact open neighborhood \(X_i'\) of the support of \(A_i\). Below, \(A'\) ranges over all perturbations supported in the \(X_i'\) with \(\|A'\|_\infty\le\epsilon_0\).

\subsection{Approximation near the support and the analytic family}\label{sec:approximation}

Let \(\cS\) be the closure in the Hausdorff metric of the set of supports of nonempty \(J_{A'}\)-holomorphic cycles of area at most \(\omega(\beta)\). It is compact because \(X\) is compact.

\begin{lemma}\label{lem:grid}
Every \(S\in\cS\) has finite two-dimensional Hausdorff measure. In each chart, for almost every translate of a fixed cubical grid in \(w_i\)-space with union of walls \(W\), the set
\[
 \mathcal B=z_i\bigl(S\cap\overline{X_i'}\cap w_i^{-1}(W)\bigr)
\]
is compact and has area zero.
\end{lemma}

\begin{proof}
By~\eqref{eq:lowerarea}, a set of points in the support of a \(J_{A'}\)-holomorphic cycle of area at most \(\omega(\beta)\) whose mutual distances are at least \(\varrho\) has at most \(C_0/\varrho^2\) elements. This estimate passes to Hausdorff limits with \(\varrho\) replaced by \(\varrho/2\). Balls centered at maximal sets of this kind cover \(S\), and the first assertion follows.

Each fixed point lies on a wall for a null set of translations. By Fubini's theorem, for almost every translation the part of \(S\cap\overline{X_i'}\) on the walls has zero two-dimensional Hausdorff measure. Its projection by \(z_i\) is compact and null.
\end{proof}

\begin{lemma}\label{lem:approx}
Given \(S\in\cS\) and \(\epsilon>0\), there are compact null sets \(\mathcal B_i\subset\C\), one for each chart, with the following property. For any \(\delta_i>0\) there are a neighborhood \(\mathcal W\) of \(S\) in \(\cS\) and a perturbation \(B\) supported in the sets \(X_i'\) with \(\|B\|_\infty\le\|A\|_\infty\). For every \(S'\in \mathcal W\), the function \(B_i\) is locally independent of \(w_i\) near \(S'\cap X_i\) and
\[
 |A_i-B_i|<\epsilon\quad\text{on }(S'\cap X_i)\setminus z_i^{-1}\bigl((\mathcal B_i)_{\delta_i}\bigr),
\]
where \(\mathcal B_\delta\) denotes the open \(\delta\)-neighborhood of \(\mathcal B\).
\end{lemma}

\begin{proof}
Fix \(S\in\cS\) and a chart, and write \(z=z_i\), \(w=w_i\). Extend \(A_i\) by zero. Choose a grid so fine that the oscillation of \(A_i(z,\cdot)\) on each cube is less than \(\epsilon\), uniformly in \(z\), and the cube diameter is smaller than the distance from \(\supp A_i\) to the complement of \(X_i'\). Translate the grid as in \Cref{lem:grid}. Let \(\mathcal B_i\) be the projected set in that lemma and write \(\mathcal B=\mathcal B_i\), \(\delta=\delta_i\).

The compact set \((S\cap\overline{X_i'})\setminus z^{-1}(\mathcal B_{\delta/2})\) avoids the walls. For some \(h_0>0\) the same set with \(S\) replaced by any sufficiently close support \(S'\) has \(w\)-distance greater than \(h_0\) from the walls, by compactness. Let \(\zeta_\delta\) vanish near \(\overline{\mathcal B_{\delta/2}}\) and equal one off \(\mathcal B_\delta\). In each open cube \(K\) choose \(w_K\in K\) and a cutoff \(\eta_K\) supported in \(K\) and equal to one at distance at least \(h_0\) from its boundary. With all cutoffs smooth and valued in \([0,1]\), put
\[
 B_i(z,w)=\zeta_\delta(z)\sum_K\eta_K(w)A_i(z,w_K).
\]
Only finitely many terms contribute. The function is supported in \(X_i'\), has norm at most \(\|A\|_\infty\), and is locally independent of \(w\) near \(S'\cap X_i\). Off \(z^{-1}(\mathcal B_\delta)\) the error on \(S'\cap X_i\) is less than \(\epsilon\) by the choice of the mesh. Intersecting the neighborhoods for the finitely many charts gives \(\mathcal W\).
\end{proof}

Fix smooth cutoffs \(0\le\widetilde\rho_i\le1\) with compact support in \(X_i\) and equal to one on \(X_i'\). We allow \(C_0\) to depend on these cutoffs. For a \(J_{A'}\)-holomorphic cycle \(T\) of \(\omega\)-area at most \(\omega(\beta)\) let \(\nu_{i,T}\) be the projected measure
\[
 \int F\,\dd\nu_{i,T}=T\bigl(\widetilde\rho_i\,z_i^*(F\,\dd a)\bigr).
\]
Its mass is bounded by \(C_0\), uniformly in \(A'\) and \(T\).

\begin{lemma}\label{lem:area}
For each fixed compact set \(\mathcal B\subset\C\) of area zero,
\begin{equation}\label{eq:small-set}
 \lim_{\delta\downarrow0}\ \sup_{A',T}\nu_{i,T}(\mathcal B_\delta)=0 .
\end{equation}
Moreover,
\begin{equation}\label{eq:defect-bound}
 \mathbf M_{g_*}(T)-T(\sigma_*)
 \le C_0\sum_i\int_{T\cap X_i'} |A_i-A_i'|^2\,z_i^*\dd a ,
\end{equation}
where the integral takes the multiplicities into account.
\end{lemma}

\begin{proof}
The measures are positive since \(z=z_i\) is \(J_{A'}\)-holomorphic. Given any sequence \(T_\nu\) of these cycles, tameness bounds their masses uniformly. By Federer--Fleming compactness~\cite[Theorem~4.10]{DW} a subsequence converges weakly to a closed integral current \(T_\infty\). The projected measures have bounded mass and common compact support, so they converge along this subsequence to the measure defined by the same formula with \(T_\infty\). It is absolutely continuous. Indeed, rectifiability gives countably many \(C^1\) surface patches up to a null set~\cite[Definitions~4.6--4.7]{DW}. On each patch \(z^*\dd a\) vanishes where the differential has rank less than two, and elsewhere \(z\) is a local diffeomorphism. For any \(\delta_\nu\downarrow0\) and fixed \(\delta'>0\) we therefore have
\[
 \limsup_\nu \nu_{i,T_\nu}(\mathcal B_{\delta_\nu})
 \le \nu_{i,T_\infty}(\overline{\mathcal B_{\delta'}}).
\]
Letting \(\delta'\downarrow0\) gives zero, which proves~\eqref{eq:small-set} by applying the argument to any sequence violating it.

Let \(e_1,e_2\) be a positive \(g_*\)-orthonormal basis of a \(J_{A'}\)-complex line \(\Pi\). For small perturbations \(\sigma_*(e_1,e_2)>0\). Since \(J_{A'}e_1\in\Pi\), we obtain
\begin{align*}
 1-\sigma_*(e_1,e_2)
 &\le |\operatorname{pr}_{\Pi^\perp}J_*e_1|^2
 \le |(J_*-J_{A'})e_1|^2\\
 &\le C_0 |A_i-A_i'|^2(z^*\dd a)(e_1,e_2).
\end{align*}
The last inequality holds because the difference of the two structures in~\eqref{eq:perturb} acts only through \(\dd z\) and \(\dd\bar z\), and \(|\dd z(e_1)|^2=(z^*\dd a)(e_1,J_{A'}e_1)\), where the area of the pair \(e_1,J_{A'}e_1\) is bounded. Integration gives~\eqref{eq:defect-bound}.
\end{proof}

For a given \(\epsilon>0\) and each \(S\in\cS\), take the sets \(\mathcal B_i\) of \Cref{lem:approx}. By~\eqref{eq:small-set} we can choose \(\delta_i>0\) with \(\nu_{i,T}((\mathcal B_i)_{\delta_i})<\epsilon^2\) for all \(A'\) and \(T\). We then take the neighborhood and perturbation of \Cref{lem:approx} for these radii. Compactness gives a finite subcover \((\mathcal W_j)_{j=1}^{\ell}\). Write \(A^{(j)}\) for the associated perturbations and \(Q_{ij}\) for their exceptional sets \((\mathcal B_i)_{\delta_i}\).

\begin{lemma}\label{lem:convex}
Let \(A'=\sum_j\varphi_j A^{(j)}\) be a convex combination, and suppose that \(\xi\) is a \(J_{A'}\)-holomorphic cycle of class \(\beta\) with \(|\xi|\in \mathcal W_j\) whenever \(\varphi_j>0\). For all sufficiently small \(\epsilon\), uniformly in the weights, every component of \(\xi\) has nonnegative first Chern number.
\end{lemma}

\begin{proof}
Let \(T\) be a component of \(\xi\). If \(\varphi_j>0\), then \(|T|\subset|\xi|\) and \(|\xi|\in \mathcal W_j\). By \Cref{lem:approx} the error on \(|T|\cap X_i'\) is less than \(\epsilon\) outside \(z_i^{-1}(Q_{ij})\), and everywhere it is at most \(2\|A\|_\infty\). Hence
\[
 \int_{T\cap X_i'}|A_i-A_i^{(j)}|^2\,z_i^*\dd a
 \le \epsilon^2\nu_{i,T}(\C)+4\|A\|_\infty^2\,\nu_{i,T}(Q_{ij})\le C_0\epsilon^2.
\]
Taking the weighted sum of these bounds and using convexity gives
\[
 \int_{T\cap X_i'}|A_i-A_i'|^2\,z_i^*\dd a
 \le\sum_j\varphi_j\int_{T\cap X_i'}|A_i-A_i^{(j)}|^2\,z_i^*\dd a
 \le C_0\epsilon^2,
\]
independently of the number \(\ell\) of sets in the cover.

Suppose that for a sequence \(\epsilon\to0\) there were components of negative first Chern number. By~\eqref{eq:defect-bound} their currents satisfy~\eqref{eq:defect} for \(J_*\) and \(g_*\), and their values on a fixed closed form representing \(c_1(TX)\) are at most \(-1\). By \Cref{lem:currents} a subsequence converges to a \(J_*\)-holomorphic cycle of negative first Chern number and area at most \(\omega(\beta)\). One of its components would contradict \Cref{lem:generic}.
\end{proof}

Let \(\Delta\) be the standard \((\ell-1)\)-simplex with barycentric coordinates \(\mathbf s=(s_1,\ldots,s_\ell)\), and let \((\rho^{(j)})_{j=1}^{\ell}\) be a partition of unity on \(\cS\) subordinate to the cover \((\mathcal W_j)\) chosen above. We choose \(0<c<1/(2\ell)\) and define
\begin{equation}\label{eq:weights}
 \psi_j(S)=c+(1-\ell c)\rho^{(j)}(S),\qquad
 \varphi_j(\mathbf s)=\frac{(s_j-2c)_+}{\sum_k(s_k-2c)_+},\qquad
 A(t,\mathbf s)=t\sum_j\varphi_j(\mathbf s) A^{(j)}
\end{equation}
for \(0\le t\le1\). The denominator is positive on \(\Delta\), since \(2\ell c<1\). The map \(\psi=(\psi_j)\) takes values in the interior \(\Delta^\circ\), and
\begin{equation}\label{eq:cover-weights}
 \mathbf s=\psi(S),\quad s_j\ge2c\qquad\Longrightarrow\qquad S\in \mathcal W_j .
\end{equation}

We subdivide \(B=[0,1]\times\Delta\) along the hyperplanes \(s_j=2c\) and triangulate it, keeping the two ends as subcomplexes and a chosen point \((0,\mathbf s^0)\) with \(\mathbf s^0\in\Delta^\circ\) as a vertex. The functions \(t\varphi_j(\mathbf s)\) are real analytic on each closed simplex and agree on common faces. By~\cite[Corollary~2.6]{Pardon} they extend to holomorphic functions \(\widehat\varphi_j\) near \(B\) in its complexification. Let \(\Omega_j\subset X\) be the open set of points near which \(A^{(j)}\) is independent of \(w\). It contains the region outside the charts, where the perturbation vanishes. On the product of \(X\) with the complexified base we consider the open set
\[
 \cU=\{(x,y):\text{ for each }j,\ \ x\in\Omega_j
                         \text{ or the germ of }\widehat\varphi_j\text{ at }y\text{ vanishes}\}.
\]
At \(s_j=2c\) the weight \(\varphi_j\) vanishes, but its germ need not vanish. This is why~\eqref{eq:cover-weights} uses a weak inequality. Over a real parameter \((t,\mathbf s)\) this set consists of the points near which every perturbation \(A^{(j)}\) with nonvanishing germ of \(\widehat\varphi_j\) is independent of \(w\), so that \(J_{A(t,\mathbf s)}\) is integrable there. For real \(y=(t,\mathbf s)\) with \(s_j<2c\), the function \(\widehat\varphi_j\) vanishes identically on every simplex through \(y\). By~\eqref{eq:cover-weights} and \Cref{lem:approx} we therefore have
\begin{equation}\label{eq:contain}
 S\subset\cU_{t,\psi(S)}\qquad\text{for all }S\in\cS,\ 0\le t\le1 .
\end{equation}

The space \(\cU\) is a family of threefolds over a neighborhood of \(B\) in its complexification. To define its complex structure, we consider a small product neighborhood in a chart and solve \(\partial_{\bar z} \Phi_j=A_i^{(j)}(z,\bar z)\) locally in the plane for each \(j\) for which the germ of \(\widehat\varphi_j\) is nonzero. The functions
\[
 \left(z,\ w-\sum_j \widehat\varphi_j(y) \Phi_j(z,\bar z),\ y\right)
\]
are the coordinates of a chart. On overlaps the differences of the functions \(\Phi_j\) are holomorphic in \(z\), and where the perturbation vanishes the change to the original coordinates is holomorphic as well. The transition functions are therefore holomorphic in the fiber and base variables jointly. Over a real parameter \((t,\mathbf s)\) the fiber is an open subset of the smooth manifold \(X\) with the complex structure \(J_{A(t,\mathbf s)}\). Over \(t=0\) we have an open subfamily of the constant family with fiber \(X\).

Let \(\cZ_\beta\) be the space of cycles in the real fibers of \(\cU\) whose class in \(H_2(X,\Z)\) is \(\beta\). It is open and closed in the space of all cycles in these fibers by \Cref{lem:trace}. Taking supports is a continuous map from \(\cZ_\beta\) to \(\cS\). Sending a cycle to its current of integration is a continuous map from \(\cZ_\beta\) to \(\mathbf I\). This follows as in the proof of \Cref{lem:extend}, since the perturbations \(A(t,\mathbf s)\) depend continuously on \((t,\mathbf s)\) in the uniform norm. The image of this map is contained in \(\mathcal V\), because \(\|A(t,\mathbf s)\|_\infty\le\|A\|_\infty\le\epsilon_1\). Let \(\bar\alpha\in H^r(\cZ_\beta)\) be the pullback of \(\widetilde\alpha\). We consider the graph
\[
 \Gamma_\epsilon=
 \{(t,\mathbf s,\xi)\in\cZ_\beta : \mathbf s=\psi(|\xi|)\}.
\]

\begin{lemma}\label{lem:graph}
The set \(\Gamma_\epsilon\) is compact. For all sufficiently small \(\epsilon\), every cycle in \(\Gamma_\epsilon\) over \(t=1\) is semi-Fano.
\end{lemma}

\begin{proof}
Given a sequence in \(\Gamma_\epsilon\), we pass to a subsequence for which the parameters and supports converge to \((t,\mathbf s)\) and \(S\). Then \(\mathbf s=\psi(S)\), and \(S\) lies in the fiber of \(\cU\) over \((t,\mathbf s)\) by~\eqref{eq:contain}. The supports of the tail of the sequence therefore lie in a compact subset of the total space of \(\cU\). On this subset the fiber metrics in finitely many analytic charts are uniformly comparable with \(g_0\), and the areas of the cycles are bounded. By Bishop's compactness theorem~\cite[Theorem~III.1.0.6]{BarletMagnusson} a subsequence converges as a sequence of local cycles, and hence as a sequence of compact cycles since the supports stay in a compact set. The limit lies in the fiber over \((t,\mathbf s)\), has support \(S\), and represents \(\beta\). As \(\psi\) is continuous, the limit belongs to \(\Gamma_\epsilon\).

At \(t=1\), condition~\eqref{eq:cover-weights} gives \(|\xi|\in \mathcal W_j\) for every \(j\) with \(\varphi_j(\mathbf s)>0\). By \Cref{lem:convex} the cycle is semi-Fano.
\end{proof}

\begin{proof}[Proof of \Cref{thm:move}]
We fix \(\epsilon\) as in \Cref{lem:graph}. Orient \(H=\{v\in\R^\ell:\sum_j v_j=0\}\) and let \(\tau\) be the Thom class of the origin in \(H\). On \(\cZ_\beta\) over \(B'=[0,1]\times\Delta^\circ\) we form the class
\[
 \eta=\bar\alpha\smile\bigl(\mathbf s-\psi(|\xi|)\bigr)^*\tau
 \in H^{r+\ell-1}_{\Gamma_\epsilon}(\cZ_\beta|_{B'}).
\]

The end faces \(t=0\) and \(t=1\) of \(B'\), with the same orientation, represent the same class in
\(H^{-(\ell-1)}(B',\omega_{B'})=H_{\ell-1}^{\bm}(B')\), since \(B'\to\Delta^\circ\) is a proper homotopy equivalence. We pull this class back to \(\cZ_\beta|_{B'}\) and multiply by \(\eta\). By proper base change and the projection formula, the pushforwards of the two restrictions of \(\eta\) coincide in \(H_c^r(\cZ_\beta|_{B'},\pi^*\omega_{B'})\). Extension by zero over the boundary of \(\Delta\) shows that these restrictions define the same element of \(G_d^r\).

At \(t=0\) we extend by zero to \(Z(X,\beta)\times\Delta^\circ\). By~\eqref{eq:contain} the fibers of \(\cU\) contain all cycles in the graph of \(\psi\), so excision identifies the restriction of \(\eta\) with the product of \(\alpha\) and the Thom class of the graph. The linear homotopy from \(\psi\) to the constant map \(\mathbf s^0\) keeps the graphs in a common compact subset. The Thom class at \(\mathbf s^0\) induces the base transition from this vertex. Thus the restriction at \(t=0\) represents \(\mathbf 1_\beta\alpha\) in \(G_d^r\). At \(t=1\) the support of \(\eta\) is contained in the open set of semi-Fano cycles by \Cref{lem:graph}. By excision the restriction of \(\eta\) lifts to \(G_d^{r,\sfF}\), as claimed.
\end{proof}

\section{Reduced Donaldson--Thomas invariants on open threefolds}\label{sec:reduced}

\subsection{Configurations and relabeling}\label{sec:configurations}

In this section we construct the map \(\DF\) and prove \Cref{thm:reduced}. Let \(U\to B\) be an analytic family of threefolds, let \(Z\subset Z_d(U/B)\) be a relatively compact open subset, and let \(n\) be an integer. The coefficient of \(q^n\) in \(\DF\) is defined by a morphism
\begin{equation}\label{eq:goaltrace}
 R\pi_!\Q_Z\longrightarrow\Q_B[-2d] .
\end{equation}

We choose \(\chi_0\le\min(0,n)\) so that \(\chi(\cO_C)\ge\chi_0\) for every compact subspace \(C\) of dimension at most one with cycle in \(\overline Z\), by \Cref{lem:compact} in \Cref{sec:ideals}. Let \(\DT_{j,0}\) be the degree of the virtual class of the Hilbert scheme of \(j\) points on a given smooth projective threefold. The degree-zero series is \(1+\sum_{j>0}\DT_{j,0}q^j\) with reciprocal
\begin{equation}\label{eq:inverse}
 \sum_{h\ge0}(-1)^h\!
       \sum_{n_1,\ldots,n_h>0} \DT_{n_1,0}\cdots \DT_{n_h,0}\,q^{n_1+\cdots+n_h}.
\end{equation}

Thus the coefficient of \(q^n\) in the quotient is indexed by tuples
\begin{equation}\label{eq:labels}
 \bn=(n_0,\ldots,n_h),\qquad n_0\ge \chi_0,\quad n_j>0\ (j>0),
 \qquad \sum_{j=0}^{h}n_j=n .
\end{equation}
The relative Douady space of \Cref{def:douady} parametrizes compact subspaces of dimension at most one in fibers of \(U\to B\).

\begin{definition}\label{def:subschemes}
For \(\bn\) as in~\eqref{eq:labels}, let \(\mathcal D_{\bn}\) be the space of tuples
\[
 (C_0,C_1,\ldots,C_h),\qquad
 \cyc(C_0)\in Z,\quad \chi(\cO_{C_0})=n_0,\quad
 \dim C_j=0,\quad \length(C_j)=n_j\quad(j>0)
\]
of compact subspaces in the same fiber of \(U\to B\), with \(\dim C_0\le1\). The supports for different labels may meet. We put \(\mathcal D_0=\coprod_{\bn}\mathcal D_{\bn}\). The sign of the summand \(\mathcal D_{\bn}\) is \((-1)^h\).
\end{definition}

Each \(\mathcal D_{\bn}\) is open in a fiber product of relative Douady spaces. The map \(\mathcal D_0\to Z\) taking a tuple to \(\cyc(C_0)\) need not be proper. An isolated point of \(C_0\) or a point of one of the \(C_j\), \(j>0\), can leave every compact set while this cycle stays fixed.

Put \(U_Z=Z\times_B U\). We record the positions and lengths of the isolated points, collapsing the support of the curve in each fiber.

\Needspace{5\baselineskip}
\begin{definition}\label{def:configurations}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The space \(U_Z^*\to Z\) is obtained from \(U_Z\) by adjoining a copy of \(Z\) and identifying, in the fiber over \(\xi\), all of \(|\xi|\) with the added point \(*\). In particular there is a base point \(*\) also over the empty cycle.
\item The space of \emph{configurations} and its section are
\[
 Y=\Sym_Z^{n-\chi_0} U_Z^*,\qquad \mathsf s:Z\longrightarrow Y,\qquad \mathsf s(\xi)=(n-\chi_0)[*],
\]
where the symmetric power of degree zero is \(Z\).
\item The space of \emph{labeled configurations} is the disjoint union over the tuples~\eqref{eq:labels} of the spaces \(\Lambda_{\bn}\), where
\[
 \Lambda_0=\coprod_{\bn} \Lambda_{\bn},\qquad
 \Lambda_{\bn}=\Sym_Z^{n_0-\chi_0}U_Z^*\times_Z\prod_{j=1}^h\Sym_Z^{n_j}U_Z^* ,
\]
and the products are taken over \(Z\). The factors have the labels \(0,1,\ldots,h\). Addition of zero-cycles defines a map \(\add_0:\Lambda_0\to Y\).
\end{enumerate}
\end{definition}

An element of \(Y\) over \(\xi\) is a zero-cycle off \(|\xi|\) of degree at most \(n-\chi_0\), completed to degree \(n-\chi_0\) by a multiple of \(*\).

The subset of \(U_Z\sqcup Z\) which is collapsed in (a) is closed and proper over \(Z\). The saturation of a closed set is its union with the collapsed fibers over a closed subset of \(Z\), and is therefore closed. Hence the quotient map is proper, and distinct fibers have disjoint saturated neighborhoods. Thus \(U_Z^*\) is a locally compact Hausdorff space, and its construction commutes with base change. The map \(\add_0\) is proper and finite-to-one, since \(h\le n-\chi_0\) and on each summand it is the passage from a quotient of the \((n-\chi_0)\)-fold fiber power of \(U_Z^*\) by a subgroup of the symmetric group to the full quotient.

The map \(\varpi_0:\mathcal D_0\to\Lambda_0\) sends \(C_0\) to the zero-cycle of its isolated points, completed by a multiple of \(*\) to total degree \(n_0-\chi_0\), and \(C_j\), for \(j>0\), to its zero-cycle in \(U_Z^*\). Let \(C_0'\) be obtained from \(C_0\) by removing the isolated points. The multiplicity of label \(0\) at \(*\) is \(\chi(\cO_{C_0'})-\chi_0\), which is nonnegative by the choice of \(\chi_0\). The map is continuous by \Cref{lem:cyclemap}, since points approaching the curve tend to \(*\). It is also proper. Indeed, over a compact set of labeled configurations the isolated points of all the subspaces stay in a compact subset of \(U\), since the quotient \(U_Z\sqcup Z\to U_Z^*\) and the finite symmetric quotients are proper. For each label the Euler characteristic is fixed on each summand, so \Cref{lem:compact} gives relative compactness, and the inverse image is closed.

\begin{definition}\label{def:groupoid}
We define a groupoid \(\Lambda_1\rightrightarrows\Lambda_0\) over \(Y\). An arrow consists of a bijection at every point of the configuration. At a point \(x\ne *\) it is a bijection, preserving multiplicities, between the labels of positive multiplicity at \(x\) in the source and in the target. At \(*\) the label \(0\) is fixed together with its multiplicity, even if this is zero, and the other labels of positive multiplicity are matched by a bijection preserving multiplicities. The bijections at different points are independent of each other. We write \(\Lambda_l\) for the space of \(l\) composable arrows and \(\add_l:\Lambda_l\to Y\) for the addition map.
\end{definition}

The label \(0\) is fixed at \(*\) because the subscheme with this label carries the curve. At points \(x\ne*\) every label describes a zero-dimensional subscheme, and the label \(0\) has no special role. The source and target of an arrow may have different numbers of labels. We describe the topology on \(\Lambda_1\) by matrices \((\zeta_{ij})\) of effective zero-cycles on the fibers of \(U_Z^*\). The zero-cycle \(\zeta_{ij}\) records the multiplicities transferred from label \(i\) to label \(j\). The row and column sums are the two objects. For each choice of the degrees of the entries we take the open subset of the product of their symmetric powers on which
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item entries in the same row or in the same column have pairwise disjoint supports,
\item \(*\) belongs to none of the entries \(\zeta_{0j},\zeta_{j0}\) with \(j>0\).
\end{enumerate}
The space \(\Lambda_1\) is the disjoint union of these sets over the degrees of the entries and the tuples~\eqref{eq:labels} of the two objects. Both maps \(\Lambda_1\rightrightarrows \Lambda_0\) are local homeomorphisms. Indeed, the supports of the entries in a row can be separated by disjoint open neighborhoods, and a nearby row sum splits uniquely among them. The argument for columns is the same. Inversion is transposition of the matrix. Composition uses the common refinement of two splittings of the middle object, and is continuous by the same description of neighborhoods.

Each \(\Lambda_l\) is an open subset of a finite disjoint union of products of symmetric powers. To see this, we follow the label of every point, counted with multiplicity, through the \(l\) bijections, and index the entries by the resulting sequences of labels. Entries with the same label at some stage must have disjoint supports, and at \(*\) the sequence is either identically zero or does not contain zero. Hence \(\add_l\) is the restriction of a proper finite-to-one map to an open subset.

\begin{lemma}\label{lem:action}
The groupoid \(\Lambda_1\rightrightarrows \Lambda_0\) acts on \(\mathcal D_0\) over \(\varpi_0\) by analytic local isomorphisms. The nerve \(\mathcal D_\bullet\) of the action groupoid has proper maps
\[
 \varpi_l:\mathcal D_l=\Lambda_l\times_{\Lambda_0}\mathcal D_0\longrightarrow \Lambda_l ,
\]
where any vertex can be used to form the fiber product, and the squares for all simplicial operators are cartesian.
\end{lemma}

\begin{proof}
We choose disjoint open sets around the finitely many points outside the curve, and a further open set, disjoint from them, which contains the whole curve. Every subscheme splits among these open sets. On each of them we apply the given bijection of labels, and for each new label we take the disjoint union of its pieces. The restriction of \(C_0\) to the neighborhood of the curve, including its embedded points, keeps the label \(0\). Its Euler characteristic is \(\chi_0\) plus the multiplicity of this label at \(*\). For the empty cycle this multiplicity is \(-\chi_0\), and the restriction is empty.

The result does not depend on the neighborhoods. For nearby families the splittings are into open and closed subfamilies, each of which is proper and flat with locally constant Euler characteristic. In particular, a point which separates from the curve inside the neighborhood of the curve follows the bijection on that neighborhood. Applying the decomposition and its inverse, the disjoint union, to the universal families gives inverse analytic morphisms between neighborhoods of the two objects. Composition is the action on the common refinement, so the formula for the nerve holds at every vertex. The analytic structure on \(\mathcal D_l\) is induced by its local isomorphisms to \(\mathcal D_0\), and the remaining assertions follow from the description as a fiber product.
\end{proof}

We write \(\mathfrak D=[\mathcal D_0/\mathcal D_1]\) for the analytic quotient stack and \(f:\mathfrak D\to B\) for its structure morphism. The groupoid is étale, so \(f\) is a Deligne--Mumford morphism. The maps \(\varpi_l\) of \Cref{lem:action} are proper. Their composites with the projections to \(Z\) need not be.

\subsection{Cancellation and virtual integration}\label{sec:labels}

On \(Y\) we consider the complex
\begin{equation}\label{eq:nerve}
 \cN^{-l}=(\add_l)_!\Q_{\Lambda_l},\qquad
 \partial=\sum_{j=0}^l(-1)^j(\partial_j)_!
 \quad(l\ge1),
\end{equation}
where \(\partial_j\) are the face maps of the nerve, and the maps in~\eqref{eq:nerve} are the traces for these local homeomorphisms, that is, summation over the sheets. By the description of \(\Lambda_l\) above and proper base change, \(R(\add_l)_!\Q_{\Lambda_l}\) is concentrated in degree zero, and its stalk is the vector space spanned by the fiber. Thus the stalk of \(\cN\) at \(y\) is the chain complex of the nerve of a finite groupoid. Each connected component of this groupoid is equivalent to \(B\Aut(\upsilon)\) for any object \(\upsilon\) in that component. A finite group has no higher homology with rational coefficients. Therefore
\[
 \cN\xrightarrow{\ \sim\ }\cL=\cH^0(\cN),\qquad
 \cL_y=\Q\{\text{orbits over }y\}.
\]
An object of the groupoid maps to the basis vector of its orbit with coefficient one.

Since \(\add_0\) is proper, we obtain a map \(\theta:\Q_Y\to\cL\) by taking the constant \((-1)^h\) on each \(\Lambda_{\bn}\) and passing from \(\cN^0\) to \(\cL\).

For \(n-\chi_0=2\) and \(y=2[p]\), let \(\ell_j\) be the multiplicity of label \(j\) at \(p\). Thus \(\ell_0=n_0-\chi_0\) and \(\ell_j=n_j\) for \(j>0\). Figure~\ref{fig:label-orbits} groups the tuples \((\ell_0,\ldots,\ell_h)\) into orbits for \(p=x\ne *\) and for \(p=*\).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.69\linewidth]{figures/label-orbits.pdf}
  \caption{Each bracket marks one orbit. The sum of the signs \((-1)^h\) in that orbit gives its coefficient in \(\theta_y(1)\). At \(*\), label \(0\) is fixed and the four tuples lie in distinct orbits.}
  \label{fig:label-orbits}
\end{figure}

\begin{lemma}\label{lem:cancel}
The map \(\theta\) factors uniquely as a map of sheaves
\[
 \Q_Y\longrightarrow \mathsf s_*\Q_Z\xrightarrow{\ \bar\theta\ }\cL .
\]
\end{lemma}

\begin{proof}
For an orbit \(O\) over \(y\notin \mathsf s(Z)\) the coefficient of \(O\) in \(\theta_y(1)\) is
\[
 c(O)=\sum_{\upsilon\in O}(-1)^{h(\upsilon)},
\]
where \(h(\upsilon)\) counts the labels other than \(0\). Fix \(x\ne *\) in \(y\). The multiset of positive multiplicities at \(x\) is constant on \(O\). Let \(s_x\) be its size and choose \(j\) occurring \(e_j>0\) times.

Mark one of the \(e_j\) labels of multiplicity \(j\) at \(x\) and remove its entire contribution there. If a nonzero label becomes empty, delete it and renumber the remaining nonzero labels in order. We always retain \(0\). The resulting objects belong to one orbit \(O'\) over \(y-j[x]\) with \(n\) replaced by \(n-j\), since only the multiset at \(x\) has changed.

An object of \(O'\) with \(h\) additional labels has \(h+1-(s_x-1)\) available labels at \(x\), including \(0\) if it is absent there. Restoring the marked piece with any of them preserves the sign. Inserting a new label in one of the \(h+1\) positions among the nonzero labels reverses it. These choices give all marked objects exactly once, even for repeated multiplicities. Thus
\[
 e_j c(O)=-(s_x-1)c(O').
\]
This gives \(c(O)=0\) for \(s_x=1\) and then for every \(s_x\) by induction. Hence \(\theta\) vanishes on the open complement \(\jmath:Y\setminus \mathsf s(Z)\hookrightarrow Y\). The exact sequence
\[
 0\longrightarrow \jmath_!\Q_{Y\setminus \mathsf s(Z)}
 \longrightarrow \Q_Y\longrightarrow \mathsf s_*\Q_Z\longrightarrow0
\]
gives the existence and uniqueness of \(\bar\theta\).
\end{proof}

Since \(\cN\to\cL\) is a quasi-isomorphism, \(\bar\theta\) defines a morphism \(\mathsf s_*\Q_Z\to\cN\) in the derived category.

For a Deligne--Mumford morphism \(f:M\to B\) of complex analytic stacks we use the relative virtual class in the sense of~\cite[Appendix~A]{Pardon}. It is obtained from a perfect complex \(T^{\vir}\) of amplitude \([0,1]\) on \(M\) and a closed embedding of the intrinsic normal cone into the vector bundle stack \(T^{\vir}[1]\). Specialization to the normal cone, proper pushforward and the complex Thom isomorphism define the relative virtual class on the open and closed locus of relative virtual dimension \(d\). By adjunction we regard it as a morphism
\begin{equation}\label{eq:virtualtrace}
 [M/B]^{\vir}:Rf_!\Q_M\longrightarrow\Q_B[-2d],
\end{equation}
extended by zero from this locus. It commutes with base change of the cone embedding and with external products~\cite[Lemmas~A.14 and~A.15]{Pardon}.

\begin{lemma}\label{lem:etaletrace}
Let \(\mathsf e:M'\to M\) be representable and étale. With the obstruction theory pulled back from \(M\), the virtual class of \(f\circ\mathsf e\) satisfies
\begin{equation}\label{eq:etaletrace}
 [M'/B]^{\vir}=[M/B]^{\vir}\circ Rf_!(\tr_{\mathsf e}),\qquad
 \tr_{\mathsf e}:R\mathsf e_!\Q_{M'}\longrightarrow\Q_M .
\end{equation}
Here \(\tr_{\mathsf e}\) is the trace, given by summation over local branches with finite support.
\end{lemma}

For the tuples in \Cref{def:subschemes} the trace-free endomorphism complex of each ideal is supported on the corresponding closed subspace. It can therefore be compared piece by piece under the local bijections of labels.

Let \(M\) be an open subset of a finite fiber product over \(B\) of relative Douady spaces of compact subspaces of dimension at most one. We put \(U_M=U\times_B M\), with projection \(p:U_M\to M\), and let \(I_j\) be the universal ideals. If there is only one ideal we omit the index. We write
\begin{equation}\label{eq:idealcomplex}
 K_j=\RHom_{U_M}(I_j,I_j)_0,\qquad
 T^{\vir}=\bigoplus_j Rp_*K_j[1],
\end{equation}
where the subscript denotes the trace-free summand.

\begin{proposition}\label{prop:pot}
The complex in~\eqref{eq:idealcomplex} carries a relative perfect obstruction theory. It commutes with base change and with restriction to open subsets of the target. It descends under independent changes of labels on disjoint open subsets covering the supports, provided that distinct nonempty labels on any one subset remain distinct there. For a projective target it gives the virtual class of the moduli space of ideal sheaves.
\end{proposition}

We prove \Cref{lem:etaletrace} and \Cref{prop:pot} in \Cref{sec:virtual}. Applied to the action of \Cref{lem:action}, \Cref{prop:pot} gives an obstruction theory on \(\mathfrak D\). Its virtual class \([\mathfrak D/B]^{\vir}\) is defined by~\eqref{eq:virtualtrace} even when the diagonal is not proper~\cite[Appendix~A]{Pardon}. With \(\pi_Y:Y\to B\) the projection, the morphism~\eqref{eq:goaltrace} is
\begin{equation}\label{eq:reducedtrace}
\begin{aligned}
 R\pi_!\Q_Z
 &\simeq R\pi_{Y!}\mathsf s_*\Q_Z
 \xrightarrow{\,R\pi_{Y!}\bar\theta\,}R\pi_{Y!}\cL
 \simeq R\pi_{Y!}\cN\\
 &\xrightarrow{\ \eqref{eq:descent}\ } Rf_!\Q_{\mathfrak D}
 \xrightarrow{\ [\mathfrak D/B]^{\vir}\ }\Q_B[-2d].
\end{aligned}
\end{equation}
The map \(\bar\theta\) is the factorization of \Cref{lem:cancel}. The map from \(R\pi_{Y!}\cN\) to \(Rf_!\Q_{\mathfrak D}\) is the composite
\begin{equation}\label{eq:descent}
 R\pi_{Y!}\cN\longrightarrow
 \left|[l]\longmapsto R(\pi_Y \add_l \varpi_l)_!\Q_{\mathcal D_l}\right|
 \xrightarrow{\ \sim\ } Rf_!\Q_{\mathfrak D},
\end{equation}
where the bars denote derived geometric realization, with the \(l\)-th term placed in homological degree \(l\). The first map is induced by the units of the adjunctions \(\varpi_l^*\dashv R\varpi_{l*}\). Since \(\varpi_l\) is proper, these are maps
\(\Q_{\Lambda_l}\to R\varpi_{l*}\Q_{\mathcal D_l}=R\varpi_{l!}\Q_{\mathcal D_l}\), and we have to show that they are compatible with the face maps.

We take an injective resolution \(\cJ^\bullet\) of \(\Q\) on the étale site of \(\mathfrak D\) and pull it back to resolutions \(\cJ_l^\bullet\) on \(\mathcal D_l\). These are again injective, because étale pullback has an exact left adjoint, the pushforward with proper supports. For each simplicial operator \(\phi:\Lambda_l\to \Lambda_k\), the cartesian square of \Cref{lem:action} gives an isomorphism of complexes of sheaves
\[
 \begin{CD}
 \mathcal D_l @>{\widetilde\phi}>> \mathcal D_k\\
 @V{\varpi_l}VV @VV{\varpi_k}V\\
 \Lambda_l @>{\phi}>> \Lambda_k
 \end{CD}
 \qquad\qquad
 \phi^* \varpi_{k*}\cJ_k^\bullet\simeq \varpi_{l*}\cJ_l^\bullet .
\]
Where \(\phi\) is a homeomorphism onto an open subset, both sides are the same restriction, and the identifications on overlaps are given by \(\cJ^\bullet\). Hence the maps
\[
 (\add_l)_!\Q_{\Lambda_l}\longrightarrow (\add_l)_! \varpi_{l*}\cJ_l^\bullet
\]
commute with the traces for all simplicial operators, where the traces are sums with finite support over the sheets. The functor \((\add_l)_!\) is exact, as the composite of extension by zero and pushforward under a proper finite-to-one map. Taking realizations and applying \(R\pi_{Y!}\), we obtain the first arrow of~\eqref{eq:descent}.

For the second arrow we use the augmented complex on \(\mathfrak D\) formed by the pushforwards with proper supports along the maps \(\mathcal D_l\to\mathfrak D\). It resolves \(\Q_{\mathfrak D}\), since after pullback to \(\mathcal D_0\) there is a distinguished lift, and inserting it at the beginning gives a contracting homotopy. The functor \(Rf_!\) is a left adjoint and commutes with realization. In degree zero the augmentation is the trace for the étale map \(\mathcal D_0\to\mathfrak D\).

\begin{lemma}\label{lem:naturality}
The morphism~\eqref{eq:reducedtrace} does not depend on the choice of \(\chi_0\). It is compatible with restriction of the space of cycles, open embeddings of targets, and base change.
\end{lemma}

\begin{proof}
Replace \(\chi_0\) by \(\chi_0-1\) and denote the resulting spaces and maps by a superscript \(+\). Adding one copy of \(*\) defines a closed embedding \(\jmath_0:Y\hookrightarrow Y^+\) whose image consists of configurations containing \(*\). On labeled configurations we add this copy to label \(0\). In each simplicial degree this gives a closed embedding \(\delta_l:\Lambda_l\hookrightarrow\Lambda_l^+\) whose image is defined by positive multiplicity of label \(0\) at \(*\). In the description of \(\Lambda_l\) by sequences of labels, the added point belongs to the entry with constant sequence \(0\). Every arrow preserves the multiplicity of this label at \(*\). Thus the square for the \(\delta_l\) and any face map is cartesian, and the restrictions
\[
 \Q_{\Lambda_l^+}\longrightarrow (\delta_l)_*\Q_{\Lambda_l}
\]
commute with the face traces. Since \(\add_l^+\delta_l=\jmath_0\add_l\), pushforward with proper supports and realization give a morphism
\[
 \cN^+\longrightarrow (\jmath_0)_*\cN .
\]

On the old labeled configurations the sign \((-1)^h\) is unchanged. The induced map \(\cL^+\to(\jmath_0)_*\cL\) therefore takes \(\theta^+\) to the composite of restriction to \(Y\) and \((\jmath_0)_*\theta\). As \(\mathsf s^+=\jmath_0\mathsf s\), uniqueness in \Cref{lem:cancel} gives the same compatibility for \(\bar\theta\). By the original bound \(\chi(\cO_{C_0'})\ge\chi_0\), the new multiplicity of label \(0\) at \(*\) is at least one for every tuple of subschemes. Hence \(\mathcal D_\bullet^+=\mathcal D_\bullet\) and \(\varpi_l^+=\delta_l\varpi_l\). The unit for this composite is the restriction above followed by \((\delta_l)_*\) of the unit for \(\varpi_l\). The augmentation in~\eqref{eq:descent} is unchanged. This proves independence of \(\chi_0\).

For an open embedding \(U'\subset U\), let \(\jmath_Z:Z'\hookrightarrow Z\) be the open subset of cycles contained in \(U'\), and let \(\jmath_Y:Y'\hookrightarrow Y\) be the open subset of configurations for which the curve and all points off the curve lie in \(U'\). Since \(\mathsf s^{-1}(Y')=Z'\), we have
\[
 (\jmath_Y)_!\jmath_Y^*\mathsf s_*\Q_Z=\mathsf s_*(\jmath_Z)_!\Q_{Z'}.
\]
We use a common lower bound \(\chi_0\). We apply \((\jmath_Y)_!\jmath_Y^*\) to the factorization in \Cref{lem:cancel} and then the counit. On the source this gives extension by zero along \(\jmath_Z\), and on the target it gives extension by zero on each configuration space. All subschemes over \(Y'\) lie in \(U'\), so that the corresponding squares in~\eqref{eq:descent} are cartesian. By base change the units for \(\varpi_l^*\dashv R\varpi_{l*}\) commute with this counit, and the relative virtual class restricts by \Cref{lem:etaletrace}. Hence the morphism for \(U'\) is the composite of \(R\pi_!(\jmath_Z)_!\Q_{Z'}\to R\pi_!\Q_Z\) and the morphism for \(U\). The same argument applies to a smaller space of cycles \(Z\).

Finally, the pointed quotients, the relative Douady spaces and the action groupoids commute with base change, and so does \(\bar\theta\) by uniqueness. The assertion follows by base change for pushforward with proper supports in~\eqref{eq:descent} and for the relative virtual class in~\eqref{eq:virtualtrace}.
\end{proof}

\begin{proof}[Proof of \Cref{thm:reduced}]
Let \(U\to B\) be a family over a finite simplicial complex, and let \(\alpha\) be a class in the term for \(U/B\) in~\eqref{eq:groups} with \(r=2d\). We take a relatively compact neighborhood \(Z\) of the support of the class in the space of cycles over the complexification of \(B\), construct~\eqref{eq:reducedtrace} there, and restrict to the geometric realization \(\lvert B\rvert\). Taking the tensor product with \(\omega_B\) and using the projection formula, we obtain
\[
 H_c^{2d}(Z,\pi^*\omega_B)
       \longrightarrow H_c^0(B,\omega_B)\longrightarrow\Q .
\]
Define \([q^n]\DF(\alpha)\) to be the image of \(\alpha\) under this composite. Compactly supported cohomology is the colimit over such neighborhoods under extension by zero. By \Cref{lem:naturality} the coefficient therefore does not depend on \(Z\), and it is compatible with both types of transition maps in \(G_d^{2d}\). For a fixed compact support it vanishes when \(n\) is smaller than the lower bound in \Cref{lem:compact}. Thus the values are Laurent series.

Suppose now that the target is proper over \(B\). Then \(Y\to Z\) is proper. We can pull the given class back to \(Y\), and its restriction along \(\mathsf s\) is the original class. By \Cref{lem:cancel} we may therefore evaluate~\eqref{eq:reducedtrace} by means of \(\theta\) instead of \(\bar\theta\), that is, by the function \((-1)^h\) on \(\Lambda_0\) in degree zero of~\eqref{eq:nerve}. By~\eqref{eq:descent} and \Cref{lem:etaletrace} for the étale map \(\mathcal D_0\to\mathfrak D\), the result is the sum of the virtual integrals over the spaces \(\mathcal D_{\bn}\) with the signs \((-1)^h\). The given class \(\alpha\) on the space of cycles is pulled back to \(\mathcal D_{\bn}\) by the map \((C_0,\ldots,C_h)\mapsto\cyc(C_0)\).

For a projective family over a connected base, let \(\DT_n(\alpha)\) be the virtual integral of the pullback of \(\alpha\) to the moduli space of ideal sheaves \(\cI_C\) with \(\chi(\cO_C)=n\), and let \(\DT_{j,0}\) be as in~\eqref{eq:inverse} for a fiber, with \(\DT_{0,0}=1\). The relative Hilbert scheme of \(j\) points is proper of relative virtual dimension zero. Its virtual class pushes forward to a class in \(H^0(B)\), which is equal to \(\DT_{j,0}\) by base change to the fibers. By compatibility with external products and pullback along the diagonal of the base, the integral over \(\mathcal D_{\bn}\) is \(\DT_{n_0}(\alpha)\prod_{j=1}^h \DT_{n_j,0}\). Summing over~\eqref{eq:labels} and using~\eqref{eq:inverse} we obtain
\begin{equation}\label{eq:propervalue}
 \DF(\alpha)=
 \left(\sum_n \DT_n(\alpha)q^n\right)
 \sum_{h\ge0}(-1)^h\left(\sum_{j>0} \DT_{j,0}q^j\right)^h
 =\frac{\sum_n \DT_n(\alpha)q^n}{\sum_{j\ge0}\DT_{j,0}q^j}.
\end{equation}
For the class \(\alpha=\alpha(X,\beta,\bgn)\) in~\eqref{eq:primaryclass} the numerator is \(Z_{\DT}(X;q\mid\bgn)_\beta\) by \Cref{lem:insertions}, and the denominator is the degree-zero series in~\eqref{eq:quotient}.
\end{proof}

\section{The correspondence on the semi-Fano locus}\label{sec:local}

For a local curve the two fiber weights can be chosen to be opposite. In this specialization the absolute invariants of both theories have formulas in terms of hook lengths. We choose lifts in Pardon's generation theorem so that evaluation on them gives precisely this specialization.

\subsection{The anti-diagonal formulas for local curves}\label{sec:diagonal}

In virtual dimension zero we use the following form of Pardon's generation theorem. The multiplicity of \(\sum_i m_i C_i\) is the multiset \(\mathbf m=(m_i)_i\). One writes \(\mathbf m'\le\mathbf m\) if
\[
 m_i=\sum_j n_{ij}m'_j,\qquad n_{ij}\in\Z_{\ge0},\qquad \sum_i n_{ij}>0\quad\text{for every }j .
\]
Restricting the construction of \Cref{def:groups} to multiplicities \(\le\mathbf m\) gives a group with a restriction map to the closed stratum of multiplicity \(\mathbf m\)~\cite[Definitions~2.1 and 3.13]{Pardon}.

By~\cite[Definitions~6.5--6.6, Proposition~6.10 and Theorem~6.12]{Pardon}, \(\bigoplus_d G_d^{2d,\sfF}\) is spanned by the images of any classes on the loci of multiplicity \(\le\mathbf m\) whose restrictions to the exact strata give the geometric local curve elements, one per topological type. Such an element is the point class on a smooth unobstructed chart of the stratum where the support is a disjoint union of smooth curves. Its topological type is the multiset of triples \((g,m,k)\) giving the genus, multiplicity and Chern number of each component. Thus to obtain algebra generators
\begin{equation}\label{eq:generators}
 y_{g,m,k},\qquad g,k\ge0,\quad m\ge1,\quad (m-1)k=0 ,
\end{equation}
it suffices to lift these point classes for connected supports and to check the same property for their products. Each \(y_{g,m,k}\) has Chern number \(mk\).

For a triple in~\eqref{eq:generators}, let \(C\) be a smooth connected projective curve of genus \(g\), and let \(L_1,L_2\) be general line bundles on \(C\) of degrees
\[
 d_1=g-1+k,\qquad d_2=g-1 .
\]
Then \(H^1(C,L_i)=0\) by Serre duality, since a general line bundle of degree at most \(g-1\) has no nonzero sections. Thus \(h^0(C,L_1)=k\) and \(h^0(C,L_2)=0\). We write \(E=L_1\oplus L_2\) also for its total space, identify \(C\) with the zero section, and let \(\TT=(\C^*)^2\) scale the two summands with parameters \(t_1,t_2\).

We compactify \(E\) by \(\overline E=\PP(\cO_C\oplus E)\), where projective spaces parametrize lines. Let \(Z'_{\GW}(E;m)\) denote the equivariant residue series for disconnected stable maps without contracted connected components, and let \(Z_{\DT}(E;m)\) denote that for ideal sheaves, as in~\cite[\S 2.1]{BP} and~\cite[\S 3.1]{Mon}. We put \(Z'_{\DT}(E;m)=Z_{\DT}(E;m)/Z_{\DT}(E;0)\).

For a partition \(\lambda\vdash m\), let \(h_\square\) be the hook length of a box, \(H_\lambda=\sum_{\square\in\lambda}h_\square\), and \(n(\lambda)=\sum_{i\ge1}(i-1)\lambda_i\). Summing the arm and leg lengths gives \(H_\lambda=m+n(\lambda)+n(\lambda^{\mathrm t})\), where \(\lambda^{\mathrm t}\) is the transpose. Put \(\delta_E=d_1+d_2=2g-2+k\).

\begin{lemma}\label{lem:specialize}
Let \(F_{g,m,k}(q)\) be the rational function given by
\begin{equation}\label{eq:hookdt}
 F_{g,m,k}(-Q)=(-1)^{m(g-1)}
   \sum_{\lambda\vdash m}Q^{(1-g)H_\lambda}
   \prod_{\square\in\lambda}(1-Q^{h_\square})^{\delta_E} .
\end{equation}
Its Laurent expansion at \(q=0\) is \(Z'_{\DT}(E;m)|_{(t_1,t_2)=(1,-1)}\), and
\begin{equation}\label{eq:localgw}
 (-\ii u)^{mk} Z'_{\GW}(E;m)\big|_{(t_1,t_2)=(1,-1)}
 = e^{-\ii mku/2} F_{g,m,k}(-e^{\ii u}).
\end{equation}
\end{lemma}

\begin{proof}
We use the first anti-diagonal formula of~\cite[Corollary~5.11, p.~3465]{Mon}, with \(q=-Q\) in our notation. Its normalization can also be read from the \(K\)-theoretic formula there. For multiplicative weights \(x_i=e^{\varepsilon t_i}\), the limit in~\cite[Proposition~5.14]{Mon} multiplies the degree-\(m\) series by \(\varepsilon^{mk}\). At \((t_1,t_2)=(1,-1)\) the hook factors give
\[
 \lim_{\varepsilon\to0}\varepsilon^{mk}
   \prod_{\square\in\lambda}
   \bigl(x_1^{h_\square/2}-x_1^{-h_\square/2}\bigr)^{-k}
    =\prod_{\square\in\lambda}h_\square^{-k}.
\]
The empty partition contributes \(M(Q)^{-\delta_E}\). After division by this degree-zero factor the summand for \(\lambda\) is
\[
 (-1)^{m d_2} Q^{m(1-g)-d_1n(\lambda)-d_2n(\lambda^{\mathrm t})}
 \prod_{\square\in\lambda}h_\square^{-k}(1-Q^{h_\square})^{\delta_E} .
\]
Since \(k=0\) or \(\lambda=(1)\), we have \(k n(\lambda)=0\) and \(h_\square^{-k}=1\). This gives~\eqref{eq:hookdt} by the formula for \(H_\lambda\).

For \(Q=e^{\ii u}\), Bryan and Pandharipande use the shifted series \(u^{mk} Z'_{\GW}(E;m)\)~\cite[\S 2.2]{BP}. At the same weights their formula~\cite[Theorem~7.1]{BP} gives
\[
 u^{mk}Z'_{\GW}(E;m)\big|_{(1,-1)}=(-1)^{m(g-1-d_2)}
 \sum_{\lambda\vdash m}
 \left(\frac{m!}{\dim\lambda}\right)^{2g-2}
 \left(\frac{\dim\lambda}{\dim_Q\lambda}\right)^{\delta_E} Q^{k c_\lambda/2},
\]
where \(\dim\lambda\) is the dimension of the irreducible representation of the symmetric group, \(c_\lambda\) is the sum of the contents of the boxes, and
\[
 \frac{m!}{\dim_Q\lambda}=\prod_{\square\in\lambda}2\sin(h_\square u/2).
\]
The sign is positive, \(k c_\lambda=0\), and \((\dim\lambda/m!)^k=1\). Thus
\[
 u^{mk}Z'_{\GW}(E;m)\big|_{(1,-1)}=\sum_{\lambda\vdash m}
          \prod_{\square\in\lambda}\bigl(2\sin(h_\square u/2)\bigr)^{\delta_E} .
\]
In~\eqref{eq:hookdt} each factor \(1-Q^h\) equals \(-\ii Q^{h/2}\,2\sin(hu/2)\). The resulting power of \(Q\) is \(Q^{kH_\lambda/2}=Q^{mk/2}\), and \((-1)^{m(g-1)}(-\ii)^{m\delta_E}=(-\ii)^{mk}\). This proves the identity in \(\C((u))\).
\end{proof}

\subsection{Local curve classes and virtual localization}\label{sec:generators}

Every irreducible compact curve in \(E\) is finite over \(C\), since the fibers are affine. A component of degree \(m'\) has Chern number \(m'(2-2g+d_1+d_2)=m'k\). The space \(Z(E,m)\) of cycles of degree \(m\) over \(C\) therefore consists of semi-Fano cycles of multiplicity at most \((m)\). In the stratum of multiplicity exactly \((m)\) the underlying curve has degree one, so is the graph of a section. Thus
\[
 Z(E,m)_{=(m)}=H^0(C,E)
\]
by sending a section to \(m\) times its graph~\cite[proof of Lemma~4.14]{Pardon}. This chart is unobstructed since \(H^1(C,E)=0\).

For a point of \(C\) we intersect a cycle with the fiber, project to \(L_i\) and take the \(l\)-th elementary symmetric function of the resulting zero-cycle in a trivialization of the line. This function on \(Z(E,m)\) has weight \(l\) for the \(i\)-th factor of \(\TT\). As the point varies, the values form a section of \(L_i^{\otimes l}\). For \(k=0\) we take enough evaluations to separate sections of each \(L_i^{\otimes l}\), \(1\le l\le m\). Their common zero set is \(\{m[C]\}\), since vanishing of all the elementary symmetric functions forces both coordinates of every point in every fiber to vanish. For \(k>0\) we have \(m=1\), and we take just \(k\) evaluations forming a basis of \(H^0(C,L_1)^*\). They exist since evaluations separate sections, and again the only common zero is \(m[C]\).

Let \(\mu_i\) count the functions chosen for \(L_i\) and put \(N=\mu_1+\mu_2-mk\ge0\). We use the finite Borel constructions over \(B_{p_1,p_2}=\PP^{p_1}\times\PP^{p_2}\) in which the weight-one lines are the pullbacks of \(\cO(1)\) from the respective factors. Thus \(t_1,t_2\) restrict to the hyperplane classes. These families define classes in~\eqref{eq:groups} by triangulating the base real analytically on each simplex~\cite[\S 3.1]{Pardon}. Complexification of the simplices gives analytic base changes, so by \Cref{lem:naturality} and base change for stable maps we may compute the pairings on the original bases with their complex orientations.

Each function of weight \(l\) defines a section of the corresponding \(l\)-th tensor power. We multiply the pullbacks of the Thom classes by these sections, dividing each factor by its weight \(l\). The resulting class \(\Theta\) has support on the section \(m[C]\) and restricts there to
\begin{equation}\label{eq:testvalue}
 t^\mu=t_1^{\mu_1}t_2^{\mu_2}.
\end{equation}
Over \(B_{p,N-p}\) this gives a class of relative cohomological degree \(2(\mu_1+\mu_2-N)=2mk\) on the locus of multiplicity at most \((m)\). We write \(\Theta_p\) for its image in \(G_{mk}^{2mk,\sfF}\) and set
\begin{equation}\label{eq:signedlift}
 y_{g,m,k}=\sum_{p=0}^N(-1)^{\mu_2+N-p}\Theta_p .
\end{equation}

\begin{proposition}\label{prop:generators}
The classes \(y_{g,m,k}\in G_{mk}^{2mk,\sfF}\) of~\eqref{eq:signedlift}, indexed by~\eqref{eq:generators}, generate the algebra \(\bigoplus_d G_d^{2d,\sfF}\) over \(\Q\).
\end{proposition}

\begin{proof}
For \(k=0\) the exact multiplicity stratum over \(B_{p,N-p}\) is the base itself. The restriction~\eqref{eq:testvalue} is zero unless \(p=\mu_1\), when it is the class of a point with sign \(+1\) in~\eqref{eq:signedlift}. Taking this point as a vertex identifies its class with that of the corresponding fiber by the base transition in \Cref{def:groups}. For \(k>0\) we have \((\mu_1,\mu_2)=(k,0)\) and \(N=0\). The evaluations identify \(H^0(C,E)\) with \(\C^k\), so \(\Theta\) is the point class of the origin.

For the product of these lifts on a disjoint union with prescribed degrees \(m_i\), the multiplicity is at most \((m_i)_i\). In the exact stratum the sum of the multiplicities equals the total degree, so all underlying components have degree one. Each target contains a component and there are as many components as targets. Thus the exact stratum is the product of the individual exact strata, and the exterior product restricts to the required point class. The empty product accounts for the empty cycle, so generation follows from~\cite[Theorem~6.12]{Pardon}.
\end{proof}

We extend \(\Theta\) by zero to the space of cycles of class \(m[C]\) in \(\overline E\). Compatibility with open embeddings allows us to compute \(\GF\) and \(\DF\) there. Before integration over the base, each coefficient of either pushforward belongs to \(\Q[t_1,t_2]_N\), the space of homogeneous polynomials of degree \(N\). Indeed, \(\Theta\) has degree \(2(\mu_1+\mu_2)\) and the relative virtual dimension is \(mk\). For the reduced series we use~\eqref{eq:propervalue}. The bases \(B_{p_1,p_2}\) with \(p_1,p_2\ge N\) detect every such polynomial, and the pushforwards restrict to smaller bases by base change.

\begin{lemma}\label{lem:localization}
The equivariant pushforwards of \(\Theta\) in the two theories on \(\overline E\) are \(t^\mu Z'_{\GW}(E;m)\) and \(t^\mu Z'_{\DT}(E;m)\), respectively.
\end{lemma}

\begin{proof}
We apply virtual localization~\cite[(1), \S 3 and Appendices~A--C]{GP}. The spaces of stable maps have equivariant embeddings by~\cite[Appendix~A]{GP}, and for ideal sheaves we use the equivariant embedding of the Hilbert scheme and the equivariant trace-free complex. Disconnected domains are treated by products for ordered components and finite quotients. We pair the localization formula with the equivariant class \(\Theta\). Each coefficient can be computed by restriction to general one-parameter subgroups which separate the weights of a projective embedding and avoid the kernels of the finitely many nonzero normal weights. The fixed loci and moving parts are then the same, and we obtain an identity over \(\Q(t_1,t_2)\).

Since \(\Theta\) is supported on \(m[C]\), only the fixed loci with this cycle contribute. Every contracted component of a stable map is connected through its domain to a nonconstant component, and hence its image also lies on \(C\). The contribution is therefore the local stable map residue multiplied by~\eqref{eq:testvalue}.

Every isolated point of a \(\TT\)-fixed subscheme is fixed by \(\TT\). Those in \(E\) lie on \(C\), but there can also be fixed points in \(\overline E\setminus E\). A fixed subscheme with cycle \(m[C]\) splits uniquely into the part supported on \(C\), including all points there, and a zero-dimensional subscheme in \(\overline E\setminus E\). The splitting holds in families on the fixed locus, since the two supports are disjoint and closed, and its inverse is the disjoint union. The obstruction theory splits by \Cref{prop:pot}. Its fixed part gives the exterior product of the virtual classes, and its moving part gives the product of the virtual normal Euler classes.

Let \(Z_\infty(q)\) be the residue series of the zero-dimensional subschemes in \(\overline E\setminus E\). The numerator and the degree-zero denominator on \(\overline E\) are then
\[
 t^\mu Z_{\DT}(E;m)Z_\infty(q)
 \qquad\text{and}\qquad
 Z_{\DT}(E;0)Z_\infty(q).
\]
Since \(Z_\infty(0)=1\), this factor cancels in the quotient.
\end{proof}

For \(f\in\Q[t_1,t_2]_N\), integration over \(B_{p,N-p}\) extracts the coefficient of \(t_1^pt_2^{N-p}\). Thus
\[
 \sum_{p=0}^N(-1)^{\mu_2+N-p}\int_{B_{p,N-p}}f(t_1,t_2)
    =(-1)^{\mu_2}f(1,-1).
\]
For \(f=t^\mu Z\) the sign cancels the value of \(t^\mu\) at \((1,-1)\). Writing \(y=\iota(y_{g,m,k})\), we obtain from \Cref{lem:localization}
\begin{equation}\label{eq:antidiagonal}
 \GF(y)=Z'_{\GW}(E;m)\big|_{(1,-1)},\qquad
 \DF(y)=Z'_{\DT}(E;m)\big|_{(1,-1)} .
\end{equation}
The evaluations are defined coefficient by coefficient since the monomial \(t^\mu\) is nonzero there.

\begin{proof}[Proof of \Cref{prop:semifano}]
Write \(a=\iota(\widehat a)\) with \(\widehat a\in G_d^{2d,\sfF}\). By \Cref{prop:generators}, \(\widehat a\) is a finite rational linear combination of products of the \(y_{g_i,m_i,k_i}\) with \(\sum_i m_i k_i=d\). Write \(y_i=\iota(y_{g_i,m_i,k_i})\).

For a product of \(s\) generators, expanding~\eqref{eq:signedlift} gives exterior products of the classes \(\Theta_{p_i}\) for the respective triples. They are represented on disjoint unions of local curves over \(\prod_{i=1}^s B_{p_i,N_i-p_i}\), where \(N_i\) is the value of \(N\) in the \(i\)-th factor. We embed each family into its projective bundle and extend the classes by zero. On the disjoint union of these projective bundles a subscheme is a tuple of subschemes of the individual targets. Euler characteristics add, and virtual classes multiply by \Cref{prop:pot}. Thus both the numerator and the denominator in~\eqref{eq:propervalue} are multiplicative, so
\[
 \DF(y_1\cdots y_s)=\prod_{i=1}^s\DF(y_i).
\]
The corresponding equality for \(\GF\) follows from \Cref{prop:product}. The empty product has value one in both theories.

By~\eqref{eq:antidiagonal} and \Cref{lem:specialize}, \(\DF(y_i)\) is the Laurent expansion of \(F_{g_i,m_i,k_i}\) at zero. Multiplying~\eqref{eq:localgw} over the factors gives the asserted identity for the product, since the exponents add to \(d\). Taking the same linear combination of the products of rational functions gives \(R_a\).
\end{proof}

\section{The correspondence for stable pairs}\label{app:pairs}

We give the analytic construction of the stable pair map in~\cite[(3.18)]{Pardon} used in \Cref{cor:pairs}, in view of~\cite[Remark~1.8]{Pardon}. For a family \(U\to B\) the sheaf \(F\) of a pair is flat over the parameters with proper support, and the stability conditions are imposed on the fibers. We include the empty pair with \(F=0\) over the zero cycle.

Near the support of a pair, gluing by local coordinates as in \Cref{lem:projective} gives a line bundle \(L\) on an open subset of \(U\) of positive degree on every component. For \(t_0\) sufficiently large, \(F\otimes L^{t_0}\) is generated by sections and has vanishing \(H^1\). A basis of \(H^0(F\otimes L^{t_0})\), of dimension \(h_F\), presents the pair as a quotient
\[
 \cO\oplus (L^{-t_0})^{\oplus h_F}\longrightarrow F .
\]
The first summand gives the section. Douady's theorem for coherent quotients~\cite[\S 9]{Douady} gives the parameter space. As for the relative Douady space, we require the differences of the base coordinates to annihilate the quotient. Indeed the proof of \Cref{lem:projective} gives the closed vanishing locus of any map to a flat coherent sheaf on a proper family of dimension at most one, by testing the images of generators after a high twist.

The basis condition and the vanishing of \(H^1\) are open, as are the dimension bounds on support and cokernel. Purity is open here since on a smooth threefold a sheaf of dimension at most one has no subsheaf of finite length exactly when it has projective dimension at most two. Freeness of the second syzygy on the fibers is open by flatness. The resulting charts, modulo changes of basis, give the moduli stack with its universal pair. There are no automorphisms, since an endomorphism killing the section factors through its finite length cokernel, and this argument holds on infinitesimal thickenings by the filtration of a flat family by powers of the maximal ideal. Local slices for the frame action exist by the implicit function theorem, using functions with independent differentials on the orbit. For a projective target this construction gives the analytification of the algebraic moduli space by the argument over local Artin bases in \Cref{lem:gaga}.

The cycle map is holomorphic on reduced parameter spaces by the criterion in~\cite[\S 2.1]{Pardon}. In the projection charts of \Cref{lem:cyclemap} the finite direct image of \(F\) is locally free over the disk times the parameters, by flatness over the parameters and torsion-freeness on each disk. Characteristic polynomials of multiplication give the symmetric functions of the cycle. Since the section has finite length cokernel, \(\chi(F)\) is bounded below over compact sets of cycles by \Cref{lem:compact} applied to the image of the section.

For fixed \(\chi(F)=n\), the cycle map is proper. Over a neighborhood \(V\) of a cycle, use the thickening \(W\subset V\times_B U\) and the embedding \(W\hookrightarrow V\times\PP^R\) of \Cref{lem:compact}. Its ideal annihilates \(F\) generically along each component by the multiplicity bound, hence everywhere by purity. This holds in reduced families since the vanishing of the multiplication map is a closed analytic condition. On \(\PP^R\) the pairs of each fixed linear Hilbert polynomial form a projective fine moduli space~\cite[Theorem~1.1 and Lemmas~2.8 and~2.10]{Lin}, taking source \(\cO\) and stability parameter of degree two. Only finitely many polynomials occur locally, as in \Cref{lem:compact}. In the product of \(V\) with these moduli spaces we impose annihilation by the ideal of \(W\), then equality of the resulting cycle in \(U\) with the parameter in \(V\). Both are closed conditions. On reduced bases this locus and the space of pairs over \(V\) represent the same functor, by viewing the sheaf on \(W\) in either ambient space. This proves properness.

For the universal pair complex \(I=[\cO\to F]\) in degrees \(0,1\) we use~\eqref{eq:idealcomplex} and the construction of \Cref{lem:atiyah}. On a fiber \(I\) has a locally free resolution in degrees \([-1,1]\), since \(F\) is Cohen--Macaulay of codimension two. The complex \(\RHom(I,\cO)\) starts in degree zero with \(\cH^0=\cO\) by the triangle \(I\to\cO\to F\). Also \(\RHom(I,F)\) has no negative cohomology, since a map from the cokernel of the section to \(F\) vanishes. Thus \(\RHom(I,I)\) starts in degree zero with only scalars there. Off the finite support of the cokernel, \(I\) is the ideal of a Cohen--Macaulay curve or the unit ideal. Consequently \(\sExt^2(I,I)\) has finite support, and the proof of \Cref{lem:perfect} gives the required amplitude and base change.

We explain the small extension test of \Cref{lem:artin} in the notation of \Cref{sec:smallextensions}. If the derived restriction of a complex to \(V_0\) is a flat sheaf over \(V_0\), the complex itself is a flat sheaf over \(V\). Indeed, filtering any module over the Artin base by powers of the ideal of \(V_0\) shows that its derived tensor with the complex is concentrated in degree zero, as in~\cite[Lemma~2.5]{PT}.

\looseness=-1
A perfect lift \(J\) of \(I_0\) determines a lift of the pair. Off the finite support of the cokernel, \(J\) is a flat sheaf, and \Cref{lem:ideal} gives the map \(J\to\det J\). It extends uniquely in the derived category across that finite set. Indeed a minimal free complex representing \(J\) at a point has terms only in degrees \([-1,1]\), as can be tested on the derived fiber. The same holds for \(\RHom(J,\det J)\). Each term has depth three at an omitted point by smoothness over the Artin base, so local cohomology with these supports vanishes in degrees below two. Trivializing \(\det I_0\) by extension from the complement of the curve, uniqueness gives the original map \(I_0\to\cO\) on restriction. The cone of \(J\otimes(\det J)^{-1}\to\cO\) thus restricts in the derived sense to \(F_0\), so it is a flat sheaf with its lifted section. This construction recovers any lift given by a pair, since the two maps agree off the finite set.

Let \(\mathsf i_V:U_{V_0}\hookrightarrow U_V\) be the small extension and set \(\mathcal K_I=\fib(L\mathsf i_V^*\mathsf i_{V*}I_0\to I_0)\). There is a natural map \(\eta:\mathcal K_I\to I_b[1]\) obtained by projecting the negative truncation of \(\cO_{U_{V_0}}\Lotimes_{\cO_{U_V}}\cO_{U_{V_0}}\) to its degree \(-1\) cohomology shifted by one, then tensoring with \(I_0\). By the calculation of \Cref{lem:tangent}, now tensoring the two-extension with the perfect complex \(I_0\), the obstruction is the trace-free part of the image of \(\eta\) under the boundary map
\[
 \RHom_{U_{V_0}}(\mathcal K_I,I_b[1])\longrightarrow
 \RHom_{U_{V_0}}(I_0,I_b[2])
   =\bigl(\cO_{U_b}\oplus\RHom_{U_b}(I_b,I_b)_0\bigr)[2].
\]
The fiber of this map is \(\RHom_{U_V}(\mathsf i_{V*}I_0,\mathsf i_{V*}I_b)[1]\) by adjunction. Projecting the target to the trace-free summand does not change \(\cH^0\) of the fiber, as in \Cref{lem:lift}. If the obstruction vanishes, \(\eta\) lifts to the projected fiber in hypercohomology, hence gives a section of \(\sExt^1_{U_V}(\mathsf i_{V*}I_0,\mathsf i_{V*}I_b)\) mapping to the germs of \(\eta\).

These germs of extensions correspond to perfect lifts by~\cite[Theorem~3.3, (3.4)--(3.10)]{HT}. The affine argument there applies to the analytic local rings. For a bounded free representative one lifts the differential, whose negative square represents the obstruction, and corrects it by a homotopy. Changing the lift by a degree-one cocycle realizes the prescribed extension~\cite[\S 3.2]{HT}. This calculation uses only free modules over the rings and the square-zero ideal. The matrices and homotopies involve finitely many germs and therefore extend to neighborhoods. The resulting local pairs agree up to unique isomorphism on overlaps by determinant normalization, so they glue.

For the dual numbers the same description identifies pair deformations with sections of \(\sExt^1(I_b,I_b)\), which equal \(\Ext^1(I_b,I_b)_0\) since the trace-free complex starts in degree one. As in \Cref{lem:tangent}, this identification is contraction with the Atiyah class.

This verifies \Cref{lem:artin}. Over cycles of Chern number \(d\), we use the trace~\eqref{eq:virtualtrace} in relative virtual dimension \(d\). Pushing it to the space of cycles and summing with weights \(q^n\) gives the linear map used in \Cref{cor:pairs}. It commutes with restriction to open targets by purity and with base change by \Cref{lem:atiyah}. For projective families the comparison in \Cref{prop:pot} identifies the resulting classes with those of~\cite[\S 2.3]{PT}.

\begin{proof}[Proof of \Cref{cor:pairs}]
Let \(\mathsf P:\bigoplus_dG_d^{2d}\to\Q((q))\) be the stable pair map constructed above. We compare it directly with \(\DF\) on the representatives in \Cref{prop:generators}. In the localization formula on \(\overline E\) only pairs with cycle \(m[C]\) contribute. By purity the sheaf of such a pair is supported on \(C\), and the pair complex is \(\cO\) off \(C\). Thus the fixed locus and its trace-free obstruction theory are those on \(E\). The equivariant pushforward of \(\Theta\) is therefore
\[
 t^\mu Z_{\mathrm P}(E;m)
   =t^\mu Z'_{\DT}(E;m),
\]
by the first identity of~\cite[Corollary~6.10, p.~3480]{Mon}. Monavari obtains it from the \(K\)-theoretic identity by~\cite[Proposition~5.14]{Mon}. The factors \(\varepsilon^{mk}\) agree in degree \(m\), and the normalization is trivial in degree zero. By \Cref{lem:localization} the two theories agree on each \(\Theta_p\) after applying \(\iota\), hence on each \(y\) in~\eqref{eq:antidiagonal}.

On disjoint unions of projective bundles the pairs and their virtual classes form exterior products. As in the proof of \Cref{prop:semifano}, \(\mathsf P=\DF\) on the image of \(\iota\). By \Cref{thm:move} this gives \(\mathsf P(\mathbf 1_\beta\alpha)=\DF(\mathbf 1_\beta\alpha)\) for every \(\alpha\in H^{2d}(Z(X,\beta),\Q)\). These are the pairings of \(\alpha\) with the stable pair and reduced ideal sheaf series on \(Z(X,\beta)\). Taking \(\alpha=\prod_j\kappa(\gamma_j)\) gives the primary correspondence by~\cite[(3.27)--(3.31)]{Pardon} and \Cref{thm:main}.
\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Proof of \Cref{cor:bps}]
Sum over curve classes as in~\cite[\S 3.6]{PT} and take logarithms in \Cref{cor:pairs}. Let \(F_{\GW,\beta}\) be the series of connected Gromov--Witten invariants, with the insertions recorded by exponential generating variables. Additivity of \(d\) gives
\[
 (-\ii u)^d F_{\GW,\beta}(u)=e^{-\ii du/2}F_{\mathrm P,\beta}(-e^{\ii u}).
\]
By the same corollary, each coefficient of \(F_{\mathrm P,\beta}\) in the insertion variables is rational in \(q\), since only finitely many decompositions of \(\beta\) into effective classes contribute. We use the comparison of algebraic and symplectic Gromov--Witten invariants~\cite[Theorem~1.1]{LT} for a Kähler form on \(X\).

Without insertions only classes with \(d=0\) contribute, by the dimension constraint. For \(d=0\) the Gopakumar--Vafa invariants of~\cite[(1.1)]{DIW} vanish for large \(g\)~\cite[Theorem~1.7]{DIW}. For each covering degree \(\ell\ge1\) in~\cite[(1.1)]{DIW}, the substitution \(-q=e^{\ii u}\) gives
\[
 \bigl(2\sin(\ell u/2)\bigr)^{2g-2}
   =(-1)^{g-1}\bigl((-q)^\ell-2+(-q)^{-\ell}\bigr)^{g-1}.
\]
Thus the multiple-cover formula gives a finite expansion of \(F_{\mathrm P,\beta}\) of the form in~\cite[Lemma~3.11]{PT}, with these invariants as coefficients and no terms with \(g<0\).

For \(d>0\), Zinger's formula~\cite[(1.13)--(1.14)]{Zin} identifies the coefficients of~\cite[(5.2)]{PT13} with signed counts of embedded curves. These counts vanish for large \(g\) by~\cite[Theorem~1.7]{DW23}. Here one may take integral insertions of positive even degree by multilinearity, since a primary insertion of degree zero gives zero by \Cref{lem:insertions}. We have
\[
 (-\ii u)^du^{2g-2}\Big(\frac{\sin(u/2)}{u/2}\Big)^{2g-2+d}
   =(-q)^{-d/2}(-1)^{g-1}\big((-q)-2+(-q)^{-1}\big)^{g-1}(1+q)^d ,
\]
which gives an expansion of the form~\cite[(3.25)]{PT}. After canceling the common factor \((-q)^{-d/2}\), equality at \(q=-e^{\ii u}\) determines the rational function of \(q\), as in \Cref{cor:reciprocity}. Uniqueness of the two expansions proves the corollary.
\end{proof}

\appendix
\crefalias{section}{appendix}

\section{Compactness for the relative Douady space}\label{sec:ideals}

Locally on the base, \Cref{lem:projective} gives projective embeddings of the proper families of curves and their finite thickenings used below.

\begin{lemma}\label{lem:projective}
Let \(p:W\to V\) be a proper holomorphic map with fibers of dimension at most one. Locally on \(V\) there is a closed embedding \(W\hookrightarrow V\times\PP^R\) over \(V\). If \(p\) is flat and \(\cF\to\cO_W\) is a homomorphism of coherent sheaves, the condition that the homomorphism vanish after base change is represented by a closed analytic subspace of \(V\).
\end{lemma}

\begin{proof}
Fix \(v\in V\). By Grauert's direct image and formal functions theorems~\cite[Hauptsätze~I and~IIa]{Grauert}, \(R^ip_*\cF=0\) for \(i\ge2\), since the infinitesimal fibers have dimension at most one. If \(H^1(W_v,\cF|_{W_v})=0\), sections on \(W_v\) lift locally over \(V\). Indeed, the successive quotients of the \(\fm_v\)-adic filtration are quotients of finite sums of \(\cF|_{W_v}\), hence have vanishing \(H^1\). Formal functions applied to \(\fm_v\cF\) gives \((R^1p_*(\fm_v\cF))_v=0\).

We now construct a line bundle on \(W\) near \(W_v\) which has positive degree on all curves in \(W_v\). We choose a smooth point on each one-dimensional component of \((W_v)_{\mathrm{red}}\), away from the other components, and lift a coordinate of the reduced curve at this point to a function on \(W\). It is invertible on an annulus in the chosen disk in the reduced central fiber, and hence on a neighborhood of a smaller closed annulus in \(W\). We cover \(W_v\) by disjoint neighborhoods of the disks together with a neighborhood of the complement of smaller disks, so that the overlaps lie in the regions where the lifted functions are invertible. By properness this covers \(W\) after \(V\) has been shrunk. We glue trivial line bundles by the lifted functions, so that the section \(1\) on the outer set is given by the coordinate on each disk. The resulting line bundle \(\cA\) has positive degree on every component of the reduced fiber.

For every coherent sheaf \(\cF\) on \(W_v\) we have \(H^1(W_v,\cF\otimes\cA^n)=0\) for \(n\gg0\). To see this, we filter by powers of the nilradical, remove the torsion of finite length on the reduced curve, and embed the remaining torsion-free sheaf into the direct image of a bundle on the normalization with cokernel of finite length. On the smooth components positivity annihilates \(H^1\) even after a fixed finite set of jets has been prescribed, and this also gives surjectivity onto the cokernel. Applying this to the ideals of first infinitesimal neighborhoods of points and of pairs of distinct points, we see that a power of \(\cA\) embeds \(W_v\). More precisely, by compactness finitely many systems of sections give local embeddings, and finitely many more separate pairs of points off a neighborhood of the diagonal. The monomials of appropriate degrees in each system put the sections in a common power of \(\cA\).

Choosing the power large enough that \(H^1(W_v,\cA^n|_{W_v})=0\), we lift the sections to \(W\). Their affine ratios together with the base coordinates generate the cotangent spaces near the central fiber. By properness there are no base points and no further identifications after \(V\) has been shrunk. Hence the lifted sections give an embedding of \(W\) into \(V\times\PP^R\).

Suppose now that \(p\) is flat. For a coherent sheaf \(\cG\) flat over \(V\) and \(n\gg0\), the sheaf \(p_*(\cG\otimes\cA^n)\) is locally free near \(v\) and commutes with analytic base change, by cohomology and base change~\cite[\S\S 7--8, proof of Theorem~3]{Dou74}. Indeed, the finite free complex computing cohomology on the base and on its fibers reduces near \(v\) to a free module in degree zero. Applying this also to the base-changed family identifies the base change map on fibers, hence locally. Generators of \((\cF\otimes\cA^n)|_{W_v}\) lift by the first paragraph and generate nearby by properness. Taking \(\cG=\cO_W\), we obtain the desired closed subspace as the common zero locus of their images in \(p_*\cA^n\).

\end{proof}

\begin{definition}\label{def:douady}
Let \(U\to B\) be a family of threefolds over a complex analytic space. The \emph{relative Douady space} of \(U\to B\) parametrizes pairs of a point \(b\in B\) and a compact subspace \(C\subset U_b\) of dimension at most one.
\end{definition}

The relative Douady space is constructed from the absolute Douady space of \(U\)~\cite[\S 9]{Douady}. We restrict to the open locus where the universal subspace has fibers of dimension at most one, take the product with \(B\), and require near a subspace of the fiber over \(b\) that the base coordinates on the universal subspace be equal to the coordinates of \(b\). By \Cref{lem:projective} this is a closed condition. The local constructions glue by their universal property and commute with base change. Over the relative Douady space there is a universal flat family. The Euler characteristic \(\chi(\cO_C)\) is locally constant, since by \Cref{lem:projective} it is the value at zero of a Hilbert polynomial and the direct images of high twists are locally free.

\begin{lemma}\label{lem:gaga}
If \(U\to B\) is the analytification of a smooth projective morphism, then the relative Douady space is the analytification of the relative Hilbert scheme of subschemes of dimension at most one.
\end{lemma}

\begin{proof}
The universal family defines a map from the analytification of the Hilbert scheme to the Douady space. By GAGA~\cite[\S 12]{Serre}, applied to coherent sheaves with an action of an Artin algebra, this map is bijective on points and on the deformations over every local Artin base. Hence it induces isomorphisms on the completed local rings. By the inverse function theorem in minimal local embeddings and the faithful flatness of completion, it is an isomorphism.
\end{proof}

\begin{lemma}\label{lem:cyclemap}
The map \(C\mapsto\cyc(C)\) from the relative Douady space to the space of one-cycles is continuous. The zero-cycle of the isolated points of \(C\), with their lengths as multiplicities, varies continuously as long as these points stay away from \(|\cyc(C)|\).
\end{lemma}

\begin{proof}
For fibers of pure dimension one the first assertion is Barlet's theorem~\cite[Chap.~V, \S 2, Théorème~8]{Barlet}, applied on the reduced parameter space. In general, choose an adapted projection onto a disk near the one-dimensional part of the central fiber. A concentric circle can be chosen to avoid the branch values, the images of singular points and the images of isolated or embedded points of the central fiber. By flatness the finite direct image is locally free over the product of an annulus about the circle with a neighborhood of the parameter. Characteristic polynomials of multiplication by linear coordinates determine the symmetric functions there, and Cauchy's formula recovers those of the one-cycle on the disk. Near an isolated point the family is finite flat, giving the second assertion. Properness keeps nearby supports in these neighborhoods.
\end{proof}

\begin{lemma}\label{lem:compact}
Let \(K\) be a compact set of one-cycles in the fibers of \(U\to B\). The Euler characteristics \(\chi(\cO_C)\) of the compact subspaces \(C\) with \(\cyc(C)\in K\) are bounded below. For every integer \(n\) and every compact subset of \(U\), the subspaces \(C\) with \(\cyc(C)\in K\) and \(\chi(\cO_C)=n\) whose isolated points lie in this subset form a relatively compact set in the relative Douady space.
\end{lemma}

\begin{proof}
Near \(K\) the multiplicities of the components are bounded by an integer \(m\ge1\), because the degrees of the branched coverings in \Cref{def:cycles} are. On the product of the space of cycles with \(U\) let \(\cI\) be the ideal of the reduced universal support. The family \(W=V(\cI^m)\) is proper over the space of cycles. Every Cohen--Macaulay curve with cycle \(\xi\) is contained in \(W_\xi\). At generic points this follows from the bound on the lengths. The image of \(\cI^m\) in the structure sheaf of the curve is then supported in dimension zero, and it vanishes because the curve has no embedded points.

By the proof of \Cref{lem:projective} the dimensions \(h^1(\cO_{W_\xi})\) are locally bounded. They bound \(h^1\) of every quotient of \(\cO_{W_\xi}\), since \(H^2\) of the kernel vanishes. This gives a common lower bound \(\chi_0\le0\) for the Euler characteristic of a Cohen--Macaulay curve, including the empty one. In general, the maximal subsheaf of finite length in \(\cO_C\) is an ideal, and the quotient is the structure sheaf of a Cohen--Macaulay curve \(C_{\mathrm{CM}}\). Hence \(\chi(\cO_C)\ge\chi(\cO_{C_{\mathrm{CM}}})\ge\chi_0\), which proves the first assertion. If \(\chi(\cO_C)=n\), this subsheaf has length
\[
 \chi(\cO_C)-\chi(\cO_{C_{\mathrm{CM}}})\le n-\chi_0 .
\]
The bound applies to embedded and isolated points alike.

Given a sequence as in the second assertion, pass to a subsequence on which the cycles converge and the isolated points have constant total length \(\ell_{\rm iso}\). Let \(V\) be a neighborhood of the limiting cycle. Listing the isolated points with repetitions gives a sequence in \(V_{\rm iso}=(V\times_B U)^{\times_V \ell_{\rm iso}}\), with \(V_{\rm iso}=V\) if \(\ell_{\rm iso}=0\). The points lie in a fixed compact set, so a subsequence converges in \(V_{\rm iso}\). On \(V_{\rm iso}\times_B U\) take the ideal of the union of the graphs of the \(\ell_{\rm iso}\) projections to \(U\) and the pullback of the universal support. Its \((m+n-\chi_0)\)-th power defines a proper family containing the corresponding members of the sequence in its fibers. Indeed, the \(m\)-th power maps into the subsheaf of finite length, and the remaining \(n-\chi_0\) powers annihilate that subsheaf at each point.

By \Cref{lem:projective} we embed this family into \(V_{\rm iso}'\times\PP^R\) over a neighborhood \(V_{\rm iso}'\) of the limiting parameters. The Hilbert polynomials of the subspaces have the form \(\deg_{\cA}(C)\,l+n\) in the twist \(l\) for the chosen polarization \(\cA\). The degree \(\deg_{\cA}(C)\) is locally bounded, since it is computed by the degrees of the cycles over the disks used to construct the polarization. After passing to a subsequence the polynomial is fixed. By \Cref{lem:gaga} and the projectivity of the Hilbert scheme~\cite[Théorème~3.2]{Grothendieck}, a subsequence converges in the Hilbert scheme of \(\PP^R\). On the product of the Hilbert scheme with \(V_{\rm iso}'\), the condition that the ideal of our family vanish on the universal subscheme is closed by \Cref{lem:projective}, and so is the condition that the subscheme lie in the prescribed fiber of \(U\to B\). The universal family over this closed locus defines a map to the relative Douady space, so that the sequence converges there.
\end{proof}

\section{Obstruction theory for ideal sheaves in analytic families}\label{sec:virtual}

For projective families the obstruction theory of ideal sheaves is induced by the trace-free Atiyah class of the universal ideal~\cite{Thomas,HT}. We construct the morphism of \Cref{prop:pot} for the ideals \(I_j\) in~\eqref{eq:idealcomplex} and prove its compatibility with relabeling.

\subsection{The trace-free complex and the Atiyah class}\label{sec:tracefree}

With \(M,p\) and \(T^{\vir}\) as in~\eqref{eq:idealcomplex}, the obstruction theory defining the cone embedding of \Cref{sec:labels} is a map
\begin{equation}\label{eq:obstruction}
 (T^{\vir})^\vee\longrightarrow\Ltr_{M/B},
 \qquad \Ltr_{M/B}=\tau_{\ge-1}\LL_{M/B}.
\end{equation}
For a closed \(B\)-embedding \(M\hookrightarrow\cY\) with ideal \(\fa\), where \(\cY\) is smooth over \(B\), the target is the complex \([\fa/\fa^2\to\Omega_{\cY/B}|_M]\) in degrees \(-1\) and \(0\). By the criterion of Behrend and Fantechi~\cite[Theorem~4.5 and \S 7]{BF}, the map~\eqref{eq:obstruction} gives a closed embedding of the cone if it is an isomorphism on \(\cH^0\) and surjective on \(\cH^{-1}\). The same criterion holds in analytic coordinates by the description of the cone through the conormal complex~\cite[Remark~A.12]{Pardon}.

\begin{lemma}\label{lem:perfect}
The complex \(T^{\vir}\) is perfect of amplitude \([0,1]\), and its formation commutes with analytic base change.
\end{lemma}

\begin{proof}
Each \(I=I_j\) is flat over \(M\) and perfect on \(U_M\). Indeed, on the smooth three-dimensional fibers the ideal has projective dimension at most two. The successive kernels in a local resolution by finite free modules remain flat over \(M\), and the last kernel is locally free on fibers, hence locally free by the local criterion for flatness. Since \(I\) has rank one, scalar multiplication splits the trace,
\[
 \RHom(I,I)=\cO_{U_M}\oplus K .
\]
The cohomology of \(K\) is supported on the universal subspace, which is proper over \(M\).

It follows that \(Rp_*K\) has bounded coherent cohomology, by the direct image theorem for the proper subspaces defined by the annihilators of the cohomology sheaves of \(K\). For a closed embedding \(M'\hookrightarrow M\) the derived base change map is an isomorphism. To see this, we push forward to \(M\) and use a resolution of \(\cO_{M'}\) by free modules of finite rank, the projection formula and the flatness of \(p\). The resolution, which may be unbounded to the left, can be truncated in each degree, since the cohomological dimension on the support is locally bounded, and the assertion can be checked near each fiber in finitely many coordinate neighborhoods of the proper support. The same argument gives the projection formula for tensor products with bounded above coherent complexes.

On a fiber the endomorphism sheaf of \(I\) is \(\cO\), by extension across codimension two. The sheaf \(\sExt^1(I,I)\) has support of dimension at most one. The sheaf \(\sExt^2(I,I)\) has finite support, because off finitely many points the subspace is empty or pure of dimension one, and its ideal has projective dimension at most one. Hence the derived fiber of \(Rp_*K[1]\) at every point is concentrated in degrees zero and one, and minimal free resolutions show that the complex is perfect of amplitude \([0,1]\). After an arbitrary analytic base change both sides of the comparison map are perfect, and the map is an isomorphism at every point by the case of a closed embedding.
\end{proof}

\begin{lemma}\label{lem:artin}
A map as in~\eqref{eq:obstruction} satisfies the Behrend--Fantechi criterion if the induced map on tangent spaces is an isomorphism at every point and if, for every small extension \(V_0\subset V\) of local Artin spaces over \(B\) whose ideal is the residue field and every map \(V_0\to M\) over \(B\), the vanishing of the induced obstruction implies that the map extends to \(V\).
\end{lemma}

\begin{proof}
By~\cite[Theorem~4.5 and \S 7]{BF} and derived Nakayama, it suffices to detect each nonzero class in \((\fa/\fm\fa)^\vee/\im T_{\cY/B,o}\) by a small extension, where \(\fm\) is the maximal ideal at \(o\). The construction in~\cite[Proposition~4.7]{BF} applies to the analytic local ring. For a representative \(\nu:\fa\to\C\), Artin--Rees gives \(\fa\cap\fm^l\subset\fm\fa\) for \(l\gg0\), so the quotient by \(\ker\nu+\fm^l\) is the required small extension of the quotient by \(\fa+\fm^l\).

\end{proof}

We construct~\eqref{eq:obstruction} from the relative truncated Atiyah classes of the universal ideals~\cite[(2.3), (2.6) and~(4.2)]{HT}. The description by germs allows us to treat the supports of different labels separately.

For each germ of a holomorphic function \(f\) on \(M\) we introduce a variable \(x_f\). Writing \(\pi_M:M\to B\) for the structure map, we use the following ring at \(o\in M\)
\[
 \colim_{\substack{\mathcal S_0\subset\cO_{M,o}\\ \mathcal S_0\ {\rm finite}}}
 \cO_{B\times\C^{\mathcal S_0},\,(\pi_M(o),(f(o))_{f\in \mathcal S_0})}.
\]
Locally a section involves finitely many functions and a holomorphic function near their graph. On \(U_M\) we replace \(B\) by \(U\) in this construction, retaining the variables \(x_f\) indexed by holomorphic germs on \(M\). Let \(\cP\) be the resulting sheaf of rings, \(\cR=\cO_{U_M}\) its quotient by evaluation, and \(\fa\) the kernel of \(\cP\to\cR\). Differentiation with respect to the added variables gives a model
\begin{equation}\label{eq:germs}
 \Omega_{\cP}=\left[\fa/\fa^2\longrightarrow\bigoplus_f \cR\,\dd x_f\right]
       \simeq p^*\Ltr_{M/B}.
\end{equation}
To see this, we start with a finite set of functions which contains the coordinates of a relative embedding. Each new variable adds a relation, namely the variable minus a local lift of its value to the old ambient space, and this adds a contractible pair to the complex. The assertion follows by taking the filtered colimit and using the flatness of \(U\to B\). Any other smooth ambient space is compared with this model through a common enlargement.

In the next formula tensor products without a subscript are taken over \(\C\) on the same underlying space. Let \(\mathfrak d\) be the kernel of the multiplication map \(\cP\otimes \cP\to \cP\). There is an augmented complex of \(\cR\)-bimodules in degrees \(-2,-1,0\),
\begin{equation}\label{eq:diagonal}
 C_{\cP}=\left[\fa/\fa^2\longrightarrow
 \mathfrak d\otimes_{\cP\otimes \cP}(\cR\otimes \cR)
 \longrightarrow \cR\otimes \cR\right]\xrightarrow{\ \sim\ } \cR .
\end{equation}
The first arrow takes \(f\) to \(f\otimes1-1\otimes f\). Exactness is seen by reducing the sequence \(0\to\mathfrak d\to \cP\otimes \cP\to \cP\to0\) to \(\cR\) on one side, which preserves exactness, and then on the other side. The new kernel is \(\Tor_1^{\cP}(\cR,\cR)=\fa/\fa^2\) with the indicated map. The identity in degree \(-2\) and the map \(1\otimes f-f\otimes1\mapsto\dd_{/U}f\) in degree \(-1\) define a map \(C_{\cP}\to \Omega_{\cP}[1]\), with the sign of the shift in the differential. Taking the derived tensor product with \(I_j\) over the right factor \(\cR\) we obtain
\[
 I_j\longrightarrow I_j\Lotimes p^*\Ltr_{M/B}[1].
\]
Since \(I_j\) is perfect, we can project to the trace-free part, and the sum over \(j\) is a morphism
\[
 \cO_{U_M}\longrightarrow
       \bigoplus_j K_j[1]\Lotimes p^*\Ltr_{M/B}.
\]
We apply \(Rp_*\), compose with \(\cO_M\to Rp_*\cO_{U_M}\), and use the projection formula from the proof of \Cref{lem:perfect}. By duality of perfect complexes this gives~\eqref{eq:obstruction}. Proper supports are needed only for the trace-free summands on the right.

\begin{lemma}\label{lem:atiyah}
The map~\eqref{eq:obstruction} just constructed commutes with base change in \(M\) and with taking germs along the supports of the subspaces. For a local embedding into \(B\times\C^N\) it agrees with the obstruction morphism induced by the usual truncated Atiyah class defined by the diagonal.
\end{lemma}

\begin{proof}
A commutative square of presentations \(\cP\to \cR\) induces a map of the augmented complexes~\eqref{eq:diagonal} and of their differentials. Under base change the coordinates are sent to the coordinates of the pulled back functions. We suppress inverse images of sheaves of rings and write \(\cP'\to \cR'\) for the new presentation and \(I_j'=\cR'\Lotimes_{\cR} I_j\). Taking the tensor product on the right first and extending scalars on the left by adjunction, we obtain a map
\[
 \cR'\Lotimes_{\cR}(C_{\cP}\Lotimes_{\cR} I_j)\longrightarrow C_{\cP'}\Lotimes_{\cR'} I_j'.
\]
Under the two augmentations it is the identity of \(I_j'\), which is the ordinary pullback by flatness over the base. Replacing the two complexes by the corresponding \(\Omega_{\cP}[1]\) we obtain the comparison induced by the map of differentials. This proves the compatibility with base change.

All formulas commute with taking germs along a closed support. For a local embedding into \(B\times\C^N\), we may use the finite presentation by its coordinates, by the comparison of presentations just proved. The exterior product of functions maps~\eqref{eq:diagonal} to the usual analytic complex of the diagonal, restricted as a sheaf of germs to the diagonal. Both augmentations resolve \(\cR\), and the maps to the conormal complex agree. A complex whose cohomology is supported on the diagonal is recovered from its germs there by pushforward. Hence the construction agrees with the usual definition of the Atiyah class.
\end{proof}

\subsection{Deformations, relabeling and comparison with the projective case}\label{sec:smallextensions}

Let \(V_0\subset V\) be a small extension of local Artin spaces over \(B\) with ideal \(\C\), and let \(V_0\to M\) be a map over \(B\) whose closed point \(o\) lies over \(b\in B\). Let
\(\mathsf i_V:U_{V_0}\hookrightarrow U_V\) be the induced closed embedding. We fix a label \(j\) and write \(I_0\) for the pullback of the universal ideal \(I_j\) to \(U_{V_0}\) and \(I_b\) for its restriction to \(U_b\). We also regard \(I_b\) as a sheaf on \(U_{V_0}\) supported on the closed fiber.

\begin{lemma}\label{lem:ideal}
Let \(\widetilde I\) be a flat sheaf lifting \(I_0\) on an open subset of \(U_V\). There is a canonical homomorphism \(\widetilde I\otimes(\det \widetilde I)^{-1}\to\cO_{U_V}\) which restricts to the inclusion \(I_0\to\cO_{U_{V_0}}\). It is injective with flat cokernel. Isomorphic lifts define the same ideal, and the construction commutes with restriction to open subsets.
\end{lemma}

\begin{proof}
The sheaf \(\widetilde I\) is perfect by the argument in the proof of \Cref{lem:perfect}. Away from the support of the original subspace it is a line bundle, so that \(\widetilde I\otimes(\det \widetilde I)^{-1}\) has a canonical trivialization there. By Hartogs' theorem in the three smooth coordinates of the threefold, with coefficients in the Artin base, the direct image of the structure sheaf of the complement of the support is \(\cO_{U_V}\). The trivialization therefore defines a canonical homomorphism as in the lemma. It restricts to the inclusion of \(I_0\), since the determinant of \(I_0\) has its canonical trivialization by the same argument. The homomorphism is injective with flat cokernel by the local criterion for flatness. The remaining assertions follow from the construction.
\end{proof}

\begin{lemma}\label{lem:tangent}
The map on relative tangent spaces induced by~\eqref{eq:obstruction} is an isomorphism. The obstruction defined by~\eqref{eq:obstruction} for the extension \(V_0\subset V\) is, for each label, the trace-free part of the connecting morphism \(\delta\) in the triangle
\begin{equation}\label{eq:connecting}
 I_b[1]\longrightarrow\tau_{\ge-1}L\mathsf i_V^*\mathsf i_{V*}I_0
 \longrightarrow I_0\xrightarrow{\ \delta\ } I_b[2].
\end{equation}
\end{lemma}

\begin{proof}
For the subspace \(C\subset U_b\) defined by \(I_b\), the tangent map is the usual identification
\[
 \Hom(I_b,\cO_C)\ \simeq\ \Ext^1(I_b,I_b)_0
\]
of the Douady tangent space~\cite[\S 9.1, Remark~3]{Douady} with the fixed-determinant tangent space~\cite[Proposition~3.26]{Thomas}. In analytic charts \Cref{lem:ideal} identifies the two deformation functors over the dual numbers, and the trace-free complex starts in degree one, so these local identifications give the global one. In~\eqref{eq:diagonal} the two pullbacks send \(f\) to \(f(o)\) and \(f(o)+\varepsilon v(f)\) for a tangent vector \(v\), agreeing on functions from \(U\). Thus \(1\otimes f-f\otimes1\) gives \(\varepsilon v(f)\), with the sign of the extension defined by the deformed ideal.

For the second assertion we lift the ambient coordinates of \(V_0\to M\) to \(V\) in a local smooth embedding over \(B\). Let \(\cR'=\cO_{U_V}\to \cR_0=\cO_{U_{V_0}}\), and let \(\mathfrak d'\) be the kernel of \(\cR'\otimes\cR'\to\cR'\). Evaluation of the relations in the ideal of the extension maps~\eqref{eq:diagonal} to the two-extension
\[
 0\longrightarrow\cO_{U_b}\longrightarrow
 \mathfrak d'\otimes_{\cR'\otimes \cR'}(\cR_0\otimes \cR_0)
 \longrightarrow \cR_0\otimes \cR_0\longrightarrow \cR_0\longrightarrow0
\]
computed in~\cite[(2.15)--(2.20)]{HT}. It is the two-extension given by the top two degrees of \(\cR_0\Lotimes_{\cR'}\cR_0\). To identify them, we reduce on the right first. The term \(\cR'\otimes \cR_0\) is flat on the left, so we resolve the kernel of \(\cR'\otimes\cR_0\to\cR_0\) over \(\cR'\) and then reduce on the left. The derived tensor product with \(I_0\) on the right gives~\eqref{eq:connecting}, since \(I_0\) is flat over \(V_0\). The trace-free part is defined by the identification
\[
 \RHom_{U_{V_0}}(I_0,I_b)\simeq \RHom_{U_b}(I_b,I_b),
\]
where the pushforward from the closed fiber is understood.
\end{proof}

\begin{lemma}\label{lem:lift}
If the trace-free part of \(\delta\) is zero, the ideal \(I_0\) lifts to an ideal on \(U_V\) whose quotient is flat over \(V\).
\end{lemma}

\begin{proof}
We construct compatible local classes of extensions. On the common underlying topological space of \(U_{V_0}\) and \(U_V\) we put
\[
 \cG_b=\RHom_{U_{V_0}}(I_b,I_b),\qquad
 \cG_0=\RHom_{U_{V_0}}(I_0,I_b)=\cO_{U_b}\oplus \cG_0^\circ ,
\]
where \(\cG_0^\circ\) is the trace-free summand. Set \(\cE=\fib\bigl(\cG_b\xrightarrow{\delta^*}\cG_0[2]\bigr)\). Applying \(\RHom_{U_{V_0}}(-,I_b[1])\) to~\eqref{eq:connecting} and using derived adjunction gives
\[
 \cH^0(\cE)=\sExt^1_{U_V}(\mathsf i_{V*}I_0,\mathsf i_{V*}I_b).
\]
Indeed, the terms of \(L\mathsf i_V^*\mathsf i_{V*}I_0\) below degree \(-1\) do not affect this group. The map \(\cH^0(\cE)\to\cH^0(\cG_b)\) records the action of the ideal of \(V_0\subset V\) on the middle term of an extension, as a map \(I_b\to I_b\). By the criterion for flatness over small extensions, the extensions mapping to the identity are precisely the flat lifts of \(I_0\).

Let \(\cE_0\) be the fiber of the composite \(\cG_b\to \cG_0^\circ[2]\). The fiber of \(\cE\to\cE_0\) is \(\cO_{U_b}[1]\), so \(\cH^0(\cE)\to\cH^0(\cE_0)\) is an isomorphism. By hypothesis the composite of the unit \(\cO_{U_{V_0}}\to \cG_b\) with \(\cG_b\to \cG_0^\circ[2]\) vanishes. The unit therefore lifts to \(\cE_0\) in the derived category, and gives a global section of \(\cH^0(\cE)\) which maps to the identity. We choose local extensions representing this section. Near every point of an overlap they are isomorphic, so by \Cref{lem:ideal} the ideals which they define agree, and hence they glue. The resulting closed subspace remains proper over \(V\).
\end{proof}

\begin{proof}[Proof of \Cref{prop:pot}]
The complex~\eqref{eq:idealcomplex} is perfect of amplitude \([0,1]\) by \Cref{lem:perfect}. By \Cref{lem:tangent,lem:lift}, applied to each label separately, the map~\eqref{eq:obstruction} satisfies the hypotheses of \Cref{lem:artin}. Hence it defines a relative perfect obstruction theory, which commutes with base change by \Cref{lem:atiyah}. Restriction of the target to an open subset containing the supports leaves the complex and the Atiyah class unchanged.

On disjoint open sets covering the supports each subspace splits into open and closed pieces, which can be relabeled independently on each open set. Empty pieces may be inserted or removed. To describe descent for the resulting étale groupoid, we consider on a chart the map
\[
 \varsigma:\coprod_j\supp(\cO_{U_M}/I_j)\longrightarrow U_M
\]
and give its source the sheaf of rings \(\varsigma^{-1}\cO_{U_M}\) of ambient germs. On the source there is a module whose restriction to the \(j\)-th summand is the germ of \(I_j\). An arrow of the groupoid identifies these modules by the given matching of labels, and on a common refinement the identifications compose as the matchings do. We thus obtain a module on the étale site of the groupoid of labeled supports.

We apply the construction of \Cref{lem:atiyah} to this module and take the trace-free summand. On each chart \(\varsigma\) is a finite union of closed inclusions, so \(\varsigma_*\) is exact. The cohomology of each trace-free complex vanishes off its support, and taking germs is exact. Pushforward by \(\varsigma\) therefore recovers the direct sum of the complexes \(K_j\) together with the morphism from the structure sheaf constructed above, as can be checked on stalks. Pushing forward by \(p\) we obtain both~\eqref{eq:idealcomplex} and~\eqref{eq:obstruction} on the quotient.

Under base change the map of conormal complexes sends the new intrinsic normal cone into the pullback of the old one by the closed embedding induced from the ideals of relations. This is the embedding of cones used in~\cite[Lemma~A.14]{Pardon}.

Suppose now that the target is projective. By \Cref{lem:gaga} the Douady space is the analytification of the Hilbert scheme, and \Cref{lem:atiyah} identifies the map~\eqref{eq:obstruction} with the algebraic obstruction morphism for fixed determinant of~\cite[(4.2)]{HT}. Indeed, the trace pairing makes the scalar and trace-free summands orthogonal and identifies \(K_j^\vee\) with \(K_j\). Relative duality in dimension three gives
\[
 (Rp_*K_j[1])^\vee\simeq Rp_*(K_j\otimes\Omega^3_{U_M/M})[2],
\]
which is the source of that morphism for a single ideal. The virtual dimension at an ideal with cycle \(\xi\) is \(\int_\xi c_1(TU_b)\) by~\cite[Lemma~1]{MNOP2}, and the virtual dimensions add for products.

It remains to compare the virtual classes over a point and over smooth projective bases. Let \(\cY\) be a smooth ambient space over the base. We pull back the specialization of the fundamental class of the base to the intrinsic normal cone \([C_{M/\cY}/T_{\cY/B}|_M]\) along the smooth chart \(C_{M/\cY}\). In this presentation the deformation is the ordinary deformation of \(\cY\) to \(C_{M/\cY}\), with the relative orientation of \(\cY\). We claim that the specialization is the fundamental class of the cone with its generic multiplicities. At a general smooth point of a reduced component we choose a finite projection to a polydisk of the same dimension for which the finite module of the central fiber is free. Since the deformation parameter is not a zero divisor, the projection together with this parameter is finite and flat near the point, and its degree is the generic length on the component.

Over a smooth base the intrinsic normal cone is of pure dimension. Its top Borel--Moore homology class is determined by the multiplicities on the smooth dense open parts of its reduced components, since the complement has no homology in this degree or above, as one sees by stratifying it by smooth stacks and using the complex orientation. The multiplicities computed on charts therefore identify the two specializations on the entire cone. We push forward to the vector bundle stack and apply the inverse of the Thom isomorphism. For the complex orientation this is the cycle class of the intersection with the zero section. This proves the comparison of virtual classes, also for products and for the finite-dimensional Borel approximations.
\end{proof}

\begin{proof}[Proof of \Cref{lem:etaletrace}]
The intrinsic cone and its embedding into the vector bundle stack pull back along \(\mathsf e\).

Consider one local branch of \(\mathsf e\), identified on a chart \(W\) of \(M\) with an open subset \(W'\subset W\). Fix a closed embedding \(W\hookrightarrow\cY\) with \(\cY\) smooth over \(B\). In the deformation of \(\cY\) to \(C_{W/\cY}\) we remove only the part of the special fiber over \(W\setminus W'\). The remaining open space has special fiber \(C_{W/\cY}|_{W'}\) and the same punctured family \(\cY\times(\mathbb A^1\setminus\{0\})\). Near \(W'\) this is the deformation for the closed embedding \(W'\hookrightarrow\cY\setminus(W\setminus W')\), by the local description \(\cO_{\cY}[t,\fa/t]\) for the ideal \(\fa\) of \(W\).

These restrictions commute with refinement of the branch and pullback to smooth charts. Thus in the descent of~\cite[Definition~A.1]{Pardon} the comparison restricts the intrinsic special fiber to each branch and identifies the punctured family over \(B\). In the specialization diagram~\cite[(A.9)--(A.10)]{Pardon} étale pullback agrees with exceptional pullback. The specialization for \(M'\) is therefore the pullback of the one for \(M\). Proper pushforward along the cone embedding and the Thom isomorphism commute with this pullback.

By adjunction the pullback of the virtual class corresponds to composition with \(Rf_!\) of the counit for \(R\mathsf e_!\dashv\mathsf e^!\). Since \(\mathsf e^!=\mathsf e^*\), this is the trace in~\eqref{eq:etaletrace}.
\end{proof}

\section{Stable maps to analytic families}\label{app:maps}

We construct \(\GF\) for analytic families \(U\to B\) of threefolds (cf.~\cite[Remark~1.8]{Pardon}).

We order the connected components of the domain \(\Sigma\) and fix their arithmetic genera. Let \(\mathfrak M\) be the stack of prestable curves of this type. The forgetful morphism from stable maps remembers the prestable domain. The stack \(\mathfrak M\) is smooth of dimension \(-3\chi(\cO_\Sigma)\) by the argument of~\cite[Proposition~2]{Behrend}. Charts are obtained by adding sufficiently many distinct smooth marked points, so that the curve becomes stable. Forgetting these points without contraction is smooth, since its pullback to a family of curves is an open subset of a configuration space in the smooth locus. These charts are analytifications of the algebraic charts for stable pointed curves. Indeed, high powers of the log canonical bundle embed such families locally, by lifting sections as in \Cref{lem:projective}, isomorphisms are represented by their graphs, and the Douady spaces of projective families are the analytifications of the Hilbert schemes by the argument of \Cref{lem:gaga}.

We put \(\mathfrak M_B=B\times\mathfrak M\), with universal curve \(\mathcal C\to \mathfrak M_B\). On each chart of \(\mathfrak M_B\) a map to a fiber of \(U\to B\) is given by its graph in \(\mathcal C\times_B U\). The condition that the projection of the graph to the domain be an isomorphism is open in the relative Douady space. Near such a fiber the projection is finite by properness, and the unit of the corresponding finite algebra is an isomorphism by flatness of both families over the parameters and Nakayama's lemma. Stability of the map is also an open condition. To see this we choose the additional marked points on nonconstant components where the differential of the map is nonzero. Nearby components with these points remain nonconstant, and every contracted component has enough special points by stability of the marked domain. Nonconstancy on every connected component is open as well. This gives an analytic stack \(\cM\) of stable maps, which is representable over \(\mathfrak M_B\). Stable maps have finite automorphism groups and no infinitesimal automorphisms. Requiring each additional marked point to map to a small transverse hypersurface, we obtain étale charts by the implicit function theorem.

\begin{lemma}\label{lem:mapcompact}
For every integer \(N\), the cycle map restricted to stable maps with no contracted connected components and \(-2\chi(\cO_\Sigma)\le N\) is proper. Over a compact set of cycles \(-2\chi(\cO_\Sigma)\) is bounded below.
\end{lemma}

\begin{proof}
We first show that the image cycle varies analytically on reduced charts. In an adapted projection to a disk, choose a smaller boundary circle avoiding the branch values and the images of nodes and contracted components of the central map. Near this circle the relevant part of the domain is finite and flat over the product of the parameters and an annulus. As in \Cref{lem:cyclemap}, characteristic polynomials of multiplication by linear coordinates on this annulus and Cauchy's formula give holomorphic dependence of the symmetric functions on the reduced parameters throughout the disk. The domain is proper and contracted components contribute no isolated points to the image. The assertion follows from the criterion in~\cite[\S 2.1]{Pardon}.

Near a nonempty cycle let \(W\) be the reduced universal support in the product of the space of cycles with \(U\). Over a small open set \(V\) of cycles we embed \(W\) into \(V\times\PP^R\) by \Cref{lem:projective}. The universal domain over a reduced chart of maps is reduced, since it is a flat family of reduced nodal curves. The universal map, together with its cycle, therefore factors through \(W\). Conversely, on the product of \(B\times V\) with the stack of stable maps to \(\PP^R\) we require that the map land in \(W_\xi\), and that the composite with \(W_\xi\hookrightarrow U\) land in \(U_b\). These are closed analytic conditions by \Cref{lem:projective} applied to the universal domain, and the composite is again stable. The condition that its image cycle be \(\xi\) is closed on the reduction by the first part of the proof, since the space of cycles is separated. The two constructions are inverse to each other on reduced charts, including isomorphisms of domains.

For the projective target \(\PP^R\) the analytic stack of stable maps is the analytification of the algebraic one, as we see from the graphs on the pointed charts. The stack of stable maps to \(\PP^R\) is proper~\cite[Theorem~3.14]{BehrendManin}. The degree of the image cycle for the chosen polarization is locally bounded, since it is computed by the degrees of the cycles over finitely many disks. It bounds the number of connected components of the domain, each of which has positive degree. Hence \(-2\chi(\cO_\Sigma)\) is bounded below, and if it is also bounded above, only finitely many distributions of the genera and degrees occur. The empty cycle corresponds to the empty map. Passing to the quotient by the finite group of permutations of the components, we obtain the assertion.
\end{proof}

Let \(\rho:\mathcal C_{\cM}\to\cM\) be the universal curve and \(f:\mathcal C_{\cM}\to U\) the universal map. Over \(\mathfrak M_B\) we use the relative obstruction theory
\begin{equation}\label{eq:mappot}
 (R\rho_*f^*T_{U/B})^\vee\longrightarrow\Ltr_{\cM/\mathfrak M_B}
\end{equation}
of~\cite[Proposition~6.2]{BF} and~\cite{Behrend}. On the analytic charts it is constructed as follows. Flatness of \(\mathcal C\to \mathfrak M_B\) identifies \(\Ltr_{\mathcal C_{\cM}/\mathcal C}\) with \(\rho^*\Ltr_{\cM/\mathfrak M_B}\), and the relative differential of \(f\) maps \(f^*\Omega_{U/B}\) to this complex. The tensor product with \(f^*T_{U/B}\), pushforward and duality of perfect complexes give~\eqref{eq:mappot}. The description by the conormal complex in~\eqref{eq:germs} shows that the construction is natural on the charts. As in \Cref{lem:perfect}, the complex \(R\rho_*f^*T_{U/B}\) is perfect of amplitude \([0,1]\) and commutes with base change, since the universal curve is proper and flat.

For a small extension \(V_0\hookrightarrow V\) as in \Cref{lem:artin} with fixed deformation of the domain, smoothness of \(U/B\) gives local lifts of the map over \(V_0\). Let \(f_b:\Sigma\to U_b\) be the restriction to the closed fiber. Differences of the local lifts define the obstruction class in \(H^1(\Sigma,f_b^*T_{U_b})\). To compare it with the image of the relations under~\eqref{eq:mappot}, we lift the target coordinate functions on small open subsets of the domain to an ambient space which is smooth over the space of domains. Their relative differentials give the component of degree zero in the conormal complex. On overlaps the differences of the lifts modulo the square of the ideal of relations give the component of degree \(-1\), whose differential is the difference of the differentials. Evaluation of the relations on the extension gives the cocycle of differences. If its class vanishes, the lifts can be adjusted and glued. First-order deformations are given by \(H^0(\Sigma,f_b^*T_{U_b})\). Hence \Cref{lem:artin} applies.

We compose the relative virtual class with the orientation class of the smooth morphism \(\mathfrak M_B\to B\). The relative dimensions of the marked charts and of the forgetful maps cancel, so Riemann--Roch gives virtual dimension
\[
 3\chi(\cO_\Sigma)+d-3\chi(\cO_\Sigma)=d .
\]
We take the quotients by the finite groups of permutations of connected components and push forward to the space of cycles by \Cref{lem:mapcompact}. This defines \(\GF\) coefficient by coefficient. The construction is compatible with base change, open embeddings and disjoint unions. For a projective target the universal differential is the algebraic one on each chart, and the comparison of specializations in the proof of \Cref{prop:pot} shows that the values of \(\GF\) are the usual integrals over the moduli spaces of stable maps.

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript was written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\begingroup
\small
\setlength{\labelsep}{0.7em}

\endgroup
\end{document}